\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage[margin=2.5cm]{geometry}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black}
\newcommand{\dd}{\mathrm{d}}\newcommand{\ee}{\mathrm{e}}
\newcommand{\Tr}{\mathrm{Tr}}\newcommand{\Var}{\mathrm{Var}}\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\Wbar}{\langle\mathcal W^2\rangle}\newcommand{\Deff}{D_{\mathrm{eff}}}

\title{Notes on Wasserstein distance and the JT gravitational ensemble}
\author{Ville Keranen\thanks{\texttt{vkeranen1@gmail.com}} \and Claude (Anthropic)}
\date{July 2026 (revised November 2026)\\[2pt]}

\begin{document}
\maketitle

\begin{abstract}
This note completes the study of the Boltzmann--Wasserstein (BW) distance, an optimal-transport
metric on quantum theories, begun in~\cite{KeranenBW}. 
There the distance was evaluated between macroscopically different theories; here we take the opposite 
limit, two independent draws of the JT-gravity ensemble, which are identical at the classical level.
The distance is computable and is controlled by the connected spectral form factor: the
\emph{ramp}, the double-trumpet wormhole, regulated by the \emph{plateau}, the spectral
discreteness. The mean is exponentially small, $\Wbar\sim S_0\,\ee^{-S_0}$, whereas uncorrelated
(Poisson) levels would give an unsuppressed $O(1)$ distance: the self-distance is a sharp
diagnostic of spectral chaos. As a metric, the BW distance renders the ensemble a point cloud:
exponentially small, strongly anisotropic, its leading principal axis a coherent ``breathing''
deformation of the low-energy spectrum. Its effective dimension grows
asymptotically as $\Deff\simeq0.42\,S_0^2$, so the distance self-averages, its relative width
shrinking as $\mathrm{std}/\mathrm{mean}\sim1/S_0$. At low temperatures it localizes on the Airy
edge, where a single Tracy--Widom mode dominates and self-averaging fails. We test the picture
with exact-diagonalization GUE and SYK simulations: in GUE the effective dimension grows
logarithmically at every temperature and is predicted at finite $N$, with no free parameters, by
the same covariance; unfolded SYK exhibits the predicted anisotropy and mode structure of the
cloud. Together with the companion result, this fixes the resolution of the metric: the microstate 
rigidity computed here is the noise floor beneath a macroscopic difference between theories.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The gravitational path integral appears to not compute the observables of a single quantum
theory. Summing over bulk geometries with several asymptotic boundaries produces connected
contributions, wormholes\footnote{A terminology clash with the companion paper~\cite{KeranenBW} is worth flagging. There
``wormhole'' referred to TFD-type eternal black holes: geometries that are topologically discs
in Euclidean signature, while containing a perfectly valid \emph{Lorentzian} wormhole, the
Einstein--Rosen bridge connecting the two exterior regions. Here we adopt the now-standard
Euclidean usage: a wormhole is a space that is topologically a cylinder in Euclidean signature,
connecting two disconnected asymptotic boundaries, the double trumpet throughout. The invariant
distinction is the number of connected components of the Euclidean boundary: one for the SK/TFD
geometry, two for the cylinder.} so that products of partition functions fail to factorize,
$\langle Z(\beta_1)Z(\beta_2)\rangle\neq\langle Z(\beta_1)\rangle\langle Z(\beta_2)\rangle$
\cite{SSS}. The standard reading is that the path integral computes \emph{ensemble averages}: it
describes not one boundary theory but a distribution over them, the connected geometries supplying
the ensemble's cumulants \cite{SSS,MarolfMaxfield}. The individual members
are non-perturbative data the smooth bulk does not resolve; what it resolves are the
\emph{statistics} of the ensemble. This is at once the source of the factorization puzzle and an
invitation: if gravity hands us an ensemble of theories, we may ask what that ensemble looks like as
a \emph{space}: how its members are spread, how far apart they sit, and what shape they form.

Such questions need a notion of distance between theories. The companion paper~\cite{KeranenBW}
introduced one: the Boltzmann--Wasserstein (BW) distance, a temperature-dependent optimal-transport
metric on quantum systems,
\begin{equation*}
  \mathcal W^2(\beta)=\min_{U\in\mathrm{U}(\mathcal D)}
  \Tr\big(\ee^{-\beta H_1}-U\,\ee^{-\beta H_2}\,U^\dagger\big)^2,
\end{equation*}
the least squared mismatch between the two unnormalized thermal operators $\ee^{-\beta H_1}$ and
$\ee^{-\beta H_2}$, minimized over all unitary alignments $U$ of their eigenbases. Its essential
simplification is that the optimization can be carried out exactly: the
optimal alignment is the monotone (rank) pairing, and $\mathcal W^2$ collapses to the Euclidean
distance between the rank-ordered Boltzmann weights, $\mathcal W^2=\sum_n(a_n-b_n)^2$ with
$a_n=\ee^{-\beta E_n}$ (Section~\ref{ss:comon}). A genuine metric on the space of spectra
thereby becomes something one computes one spectrum against another.

Why this distance and not another? The alternatives are instructive: some are ill-defined on discrete spectra, others are well-defined but hard to compute or compare the wrong thing, and these obstructions are the motivation. Distances that compare spectral densities pointwise, such as relative entropy or $L^2$, are ill-defined here before any gravity is attempted: two draws share a smooth
density, so what distinguishes them is where the individual levels sit, and there the objects
compared are mutually singular. They are sets of $\delta$-functions at distinct energies, so the
relative entropy between them is \emph{infinite} however close the levels lie. Smearing makes
such divergences finite but regulator-dependent. The Wasserstein distance is built instead on the
ground metric of energy: it measures how far the eigenvalues must \emph{move} to align, staying
finite between singular distributions, with no smearing scale, and small precisely when the
spectra are close.

Quantum-information metrics between the Gibbs states themselves, such as fidelity or the
relative entropy of the density matrices, are finite, but compare the wrong thing or at the
wrong price. Without an optimization over the relative eigenbasis they are dominated by its
Haar-random misalignment: two independent draws are nearly orthogonal however similar their
spectra, and the answer depends on eigenvector statistics that the spectral ensemble does not
even fix. With the optimization (the analogue of the $\min_U$ above, which is what converts a
basis-noise meter into a spectral metric) they reduce to sorted-spectra functionals, but ones
carrying normalizations $1/Z$ and fractional powers of $\ee^{-\beta H}$, whose ensemble averages
demand quenched ratios and replica continuations.

The BW distance avoids every one of these obstructions at once. The one-dimensional transport problem is solved exactly by the rank
pairing, $\mathcal W^2=\sum_n(a_n-b_n)^2$, the $n$-th level of one draw against the $n$-th of the
other, so the distance is the Boltzmann-weighted displacement of one spectrum from the other (the
rigidity), with the quadratic cost turning level displacements into the variances that
Gaussian level statistics control. It is a true metric on theories identified when unitarily
equivalent, that is, on the space of spectra, so the ``geometry of the ensemble'' below is
geometry in the literal sense. (For an ensemble whose members carry distinguished operators
beyond the Hamiltonian, such as SYK, this identification is a projection; we return to it in
Section~\ref{sec:disc}.) And it is \emph{quadratic in the unnormalized Boltzmann
operator}, the very currency of the gravitational path integral: one connected two-boundary
amplitude for the mean, a fixed finite number of boundaries for every cumulant, no replicas
anywhere.

The companion paper used this metric to compare two \emph{distinct} theories (two BTZ black
holes at different cosmological constant, or a $T\bar T$ deformation), where the leading
separation is macroscopic: the difference of horizon areas $\tfrac18(\delta A/4G)^2$, computed by
a classical Schwinger--Keldysh wormhole saddle, an area comparator, or time-averaged correlators,
depending on the regime. The present paper asks whether the metric survives at the opposite,
\emph{finest} scale. Two i.i.d.\ draws from the ensemble are identical at the classical level:
they share a smooth spectrum, so the macroscopic term vanishes identically and each of those
methods degenerates. What remains is microstate \emph{rigidity}: the fluctuation of the discrete
levels about the common smooth density. The questions become metric questions about the ensemble
itself: how far apart two draws sit, how the distance fluctuates from pair to pair, and what
size, dimension and principal axes the resulting cloud of theories has. (The mixed case, theories
differing both macroscopically and in their microstates, superposes the two regimes; we return to
it in Section~\ref{sec:disc}.)

The ensemble-averaged BW distance is controlled by the connected
\emph{spectral form factor}, read through a weighted integral over time: built from the
\emph{ramp}, the double-trumpet wormhole, and cut off by the \emph{plateau}, the spectral
discreteness \eqref{eq:master}. A priori one might have guessed that a distance between two
discrete spectra knows only about the discreteness itself. The surprise is the opposite: the
magnitude is set by the ramp, the dynamical wormhole correlation, with the discreteness entering
only as its regulator, and the mean comes out exponentially small, $\Wbar\sim S\,\ee^{-S}$.\footnote{Throughout,
$S_0$ denotes the extremal entropy, the logarithm of the $\ee^{S_0}$ near-extremal ground-state
degeneracy, and $S=S(E)=\ln\bar n(E)$ the microcanonical entropy; at the $O(1)$ temperatures where
our headline scalings are quoted the two agree up to subleading terms and are used interchangeably,
the relation $S=S_0-\tfrac32\ln\beta+O(1)$ being made precise in Section~\ref{sec:airy}.} Two
draws of the same $O(1)$-temperature theory are thus $\ee^{-S/2}$-close. The scale to hold this
against: each thermal operator has squared norm $\Tr\,\ee^{-2\beta H}=Z(2\beta)\sim\ee^{S}$, so
the \emph{normalized} separation is $\Wbar/Z(2\beta)\sim S\,\ee^{-2S}$, against $\ee^{-S}$ for
uncorrelated levels; unless stated otherwise, we quote distances in the unnormalized units of the
definition above, as the resolution-floor discussion of Section~\ref{sec:disc} switches to the
normalized form. The linear entropy factor
is itself a diagnostic of chaos: an uncorrelated (integrable) spectrum, all plateau and no ramp,
gives an unsuppressed $O(1)$ distance instead (Section~\ref{ss:value}). The same two-level correlator
fixes the variance (two double trumpets), and with it the \emph{shape} of the cloud: an
exponentially tight, strongly anisotropic shell whose effective dimension \emph{grows} with the
entropy, asymptotically as $\Deff\simeq0.42\,S^2$, so the distance self-averages. We make the picture concrete in
JT gravity and corroborate it with exact-diagonalization SYK and GUE, finding the cloud's
principal axes to be the typical spectral-density fluctuations of its members.

\paragraph{Scope.} The explicit results (the rigidity $\Sigma^2\simeq\frac1{2\pi^2}\ln\bar n$,
the distance $\Wbar\sim S_0\,\ee^{-S_0}$, and the self-averaging $\Deff\sim S^2$) are specific
to black holes with a \emph{large degeneracy at the bottom of the chaotic band}: the
near-extremal regime, whose throat is the Schwarzian/JT matrix model. The mechanism is the
weighting: $\ee^{-2\beta E}/\bar\rho(E)$ concentrates the distance at the bottom of the spectrum,
and an extremal degeneracy keeps the density there exponentially large. The relevant
statistics are then the universal bulk ramp with a controlled Airy edge, and the $\ee^{S_0}$
floor states supply exponentially many independent fluctuations, enough to self-average. Without
such a degeneracy (non-rotating BTZ, a generic large AdS black hole) the same weighting
localizes onto the few lowest, sparsely spaced microstates and the distance is expected to be power-law
rather than $\ee^{-S}$. We
therefore present the results as statements about the near-extremal regime; the non-extremal case
still \emph{poses} a sharp question, the rigidity of the lowest black-hole microstates, but
not one we answer here.

\paragraph{Outline and relation to prior work.} Section~\ref{sec:review} reviews standard JT
material; what is carried forward is the energy-resolved spectral form factor and the
identification of the late-time plateau with the coincident-energy cutoff. Readers familiar with
these may skip it. Section~\ref{sec:setup} reviews the BW distance (kept brief, with details
in~\cite{KeranenBW}) and computes its ensemble cumulants: Wick contractions organize them into
necklace diagrams whose propagators are number covariances, the mean being the Boltzmann-weighted
number variance, $\Wbar=2\beta^2\!\int\!\dd E\,\ee^{-2\beta E}\,\Sigma^2(E)/\bar\rho(E)$.
Section~\ref{sec:var} evaluates the mean and the variance in JT. The number-variance/form-factor
relation is classical random-matrix theory; the version needed here differs in that only the
window's upper edge contributes, which we show explicitly in JT; we have not found this
precise statement in the literature, though we suspect it is not new. The mean comes out
$\sim S_0\,\ee^{-S_0}$ and the variance $\sim\ee^{-2S_0}$; the factor of $S_0$, the logarithm of
the plateau scale, marks the distance as non-perturbative in the genus expansion. Rigorous bounds
on Wasserstein distances between random-matrix spectra exist in the mathematics literature; our
additions are the Boltzmann-weighted, unnormalized setting, the gravitational identification, and
the explicit variance. Section~\ref{sec:geom} contains the main new results: the geometry of the
ensemble as seen by the BW metric: the principal spectral-density fluctuations by which
typical members differ (a Karhunen--Lo\`eve analysis of the wormhole covariance) and the
effective dimensionality of the cloud. Section~\ref{sec:airy} develops the low-temperature limit,
where the distance becomes a Tracy--Widom/FZZT-brane observable and the effective dimension a
second R\'enyi entropy of the brane ensemble (the ingredients standard, the R\'enyi
identification new), and closes with exact-diagonalization SYK, kept deliberately modest in
scale, whose purpose is to exhibit the microscopic ensemble as a point cloud realizing the
geometric picture. Section~\ref{sec:disc} summarizes and collects future directions; the
appendices gather the SYK and GUE numerics.

\section{Quick review of the gravitational ensemble and the spectral form factor}\label{sec:review}
This section collects the standard facts we use later: that the gravitational path integral
computes ensemble averages, that the leading connected two-boundary amplitude is the double
trumpet, and that the spectral form factor can be written as a Fourier transform in the
\emph{energy difference}. Readers fluent in \cite{SSS} can skip to Section~\ref{sec:setup}; the
one object worth isolating is the local form factor \eqref{eq:sff}, which Section~\ref{sec:setup}
feeds directly into the number variance.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{draft_figs/bw_sff_anatomy.pdf}
  \caption{Anatomy of the spectral form factor (schematic). The early-time \emph{slope} is the
  disconnected/disk contribution; the linearly rising \emph{ramp} is produced by the connected
  double-trumpet (cylinder) two-level correlator; the late-time \emph{plateau} reflects the
  discreteness of the spectrum and sets in at the Heisenberg time $t_H\sim\ee^{S}$. The same two
  ingredients, ramp and plateau, organize the mean and variance of the BW distance below.}
  \label{fig:sffanatomy}
\end{figure}

\subsection{The ensemble and the double trumpet}\label{ss:ensemble}
A boundary partition function $Z(\beta)=\Tr\,\ee^{-\beta H}$ is computed in the bulk by
summing over geometries with one asymptotic boundary of renormalized length $\beta$.
Products $Z(\beta_1)\cdots Z(\beta_k)$ additionally receive contributions from geometries
with several boundaries, including \emph{connected} ones (wormholes), so the products do not
factorize, $\langle Z(\beta_1)Z(\beta_2)\rangle\neq\langle Z(\beta_1)\rangle\langle Z(\beta_2)\rangle$.
The standard reading \cite{SSS,MarolfMaxfield} is that the path integral computes
\emph{averages} over an ensemble of boundary theories, the connected geometries supplying the
ensemble cumulants. We write $\langle\,\cdot\,\rangle$ for this average and $\langle\,\cdot\,\rangle_{\rm c}$
for its connected part. In JT gravity the leading connected piece is the \emph{double
trumpet}, two trumpets (i.e.\ geometries ending on a hole cut into the bulk by hand, a geodesic
of circumference $b$) glued along this hole and the $b\,\dd b$ integral below then sums over the
sizes of the hole
\begin{equation}\label{eq:DT}
  \langle Z(\beta_1)Z(\beta_2)\rangle_{\rm c}
  =\int_0^\infty b\,\dd b\;Z_{\rm tr}(\beta_1,b)\,Z_{\rm tr}(\beta_2,b)
  =\frac{\sqrt{\beta_1\beta_2}}{2\pi(\beta_1+\beta_2)},
\end{equation}
with $Z_{\rm tr}(\beta,b)=\ee^{-b^2/4\beta}/(2\sqrt{\pi\beta})$ the JT gravity Euclidean path integral in the trumpet geometry.

\subsection{The spectral form factor from the double trumpet}\label{ss:sff}
\paragraph{The form factor the double trumpet gives.} Continuing the two boundary lengths to
complex-conjugate values $\beta_{1,2}=\beta\pm it$ turns \eqref{eq:DT} into the connected
\emph{spectral form factor},
\begin{equation}\label{eq:SFFcanon}
  \big\langle Z(\beta+it)\,Z(\beta-it)\big\rangle_{\rm c}=\frac{\sqrt{\beta^2+t^2}}{4\pi\beta}
  \;\xrightarrow{\;t\gg\beta\;}\;\frac{|t|}{4\pi\beta},
\end{equation}
rising from $\langle Z(\beta)^2\rangle_{\rm c}=1/4\pi$ at $t=0$ to the linear \emph{ramp}
$|t|/4\pi\beta$.

\paragraph{Resolving in energy.} Fixed-energy observables need the form factor before the thermal
smearing. The double inverse Laplace transform of \eqref{eq:DT} is the connected density--density
correlator,
\begin{equation}\label{eq:rhorho}
  \big\langle\rho(E_1)\rho(E_2)\big\rangle_{\rm c}
  =-\frac{1}{4\pi^2}\,\frac{E_1+E_2}{\sqrt{E_1E_2}\,(E_1-E_2)^2}
  \;\xrightarrow{\;E_1\to E_2\;}\;-\frac{1}{2\pi^2(E_1-E_2)^2},
\end{equation}
where we record the near coincident energy limit for future use. Holding the
mean energy $E=\tfrac12(E_1+E_2)$ fixed and Fourier transforming only in $\omega=E_1-E_2$ defines the \emph{local}
(microcanonical) form factor~\cite{doublecone,Saad1910},
\begin{equation}\label{eq:sff}
  \mathcal K(E,t)\equiv\int\dd\omega\;\ee^{i\omega t}\,
  \big\langle\rho(E+\tfrac\omega2)\,\rho(E-\tfrac\omega2)\big\rangle_{\rm c},
\end{equation}
the energy-resolved object the rest of the paper feeds into the number variance. It is related to the $\beta$-space version (\ref{eq:SFFcanon}) through the Boltzmann smearing\footnote{The $\delta$-term bookkeeping: Boltzmann-averaging the bulk kernel \eqref{eq:Kexact} alone gives
$\int_0^\infty\dd E\,\ee^{-2\beta E}\mathcal K(E,t)=\sqrt{\beta^2+t^2}/4\pi\beta-\tfrac{1}{4\pi}$:
the constant deficit is the static value
$\langle Z(\beta)^2\rangle_{\rm c}=\Var Z(\beta)=\tfrac{1}{4\pi}$, $\beta$-independent. Being the
large-$\beta$ asymptote of \eqref{eq:SFFcanon}, it inverse-Laplace-transforms ($2\beta\to E$) to
$\tfrac{1}{4\pi}\,\delta(E)$: in the energy-resolved bookkeeping the variance sits entirely at the
spectral edge, while the Hadamard-regulated bulk $\mathcal K$, with $\mathcal K(E,0)=0$, carries
none of it. Every observable below uses the bulk $\mathcal K$ with the edge treated separately
(Section~\ref{sec:airy}), so the two are never double-counted.}
\begin{equation}\label{eq:ZZmicro}
  \langle Z(\beta+it)Z(\beta-it)\rangle_{\rm c}=\frac{1}{4\pi}+\int\dd E\;\ee^{-2\beta E}\,
  \mathcal K(E,t),
\end{equation}
the constant being the spectral-edge $\tfrac{1}{4\pi}\,\delta(E)$ term written out, so that the
integral carries only the bulk kernel.
Carried out on \eqref{eq:rhorho}, the transform
\eqref{eq:sff} closes in Bessel functions,
\begin{equation}\label{eq:Kexact}
  \mathcal K(E,t)=\frac{|t|}{2\pi}\Big[\int_0^{2E|t|}\!J_0(s)\,\dd s-J_1\!\big(2E|t|\big)\Big],
\end{equation}
that is, $|t|$ times a function of $\lambda\equiv2E|t|$ alone.

\paragraph{The ramp and a Thouless time.} At late times \eqref{eq:Kexact} is the linear ramp,
\begin{equation}\label{eq:ramp}
  \mathcal K(E,t)\;\xrightarrow{\;\lambda\gg1\;}\;\frac{|t|}{2\pi}
\end{equation}
The long time limit is related to small $\omega = E_1-E_2$ by the Fourier transform (\ref{eq:sff}) as $\omega$ and $t$ are Fourier conjugates. 
Thus, the ramp is generated by the nearly coincident energy region of the density correlator $\propto 1/\omega^2$.
On the other hand at early times $\mathcal K\to E\,t^2/2\pi$. Their crossover at $\lambda\sim1$ is a \emph{Thouless time}
\begin{equation}\label{eq:thouless}
  t_{\rm dip}(E)\sim\frac{1}{E},
\end{equation}
the time to resolve the bandwidth (the band runs from the edge $0$ up to $E$).

\paragraph{The plateau is non-perturbative.} 
There is a maximum time up to which the ramp can continue. This can be seen from the energy space density correlator, as the smooth part creating the ramp $\propto 1/(E_1 - E_2)^2$ is cut off in a system with discrete energy levels, at the level spacing $\omega = E_1 - E_2 \sim 1/\bar{\rho}(E)$. Again by the Fourier conjugacy a minimum in $\omega$ relates to a maximum time $t_H \sim 1/\omega_{\rm min} \sim \bar{\rho}(E)$ where $t_H$ denotes the Heisenberg time defined as $t_H = 2\pi \bar{\rho}(E)$. So the true form factor saturates as,
\begin{equation}\label{eq:rampplateau}
  \mathcal K(E,t)=\begin{cases}\,|t|/2\pi, & t_{\rm dip}\lesssim|t|<t_H\quad(\text{ramp}),\\[3pt]
  \,\bar\rho(E), & |t|>t_H\quad(\text{plateau}).\end{cases}
\end{equation}
The \emph{plateau} comes not from any smooth geometry but from the spectral \emph{discreteness}: it is
the Fourier image of a contact term $\bar\rho(E)\,\delta(\omega)$, absent from the perturbative
correlator \eqref{eq:rhorho} and non-perturbative in $\ee^{-S}$ (the spectrum is a sum of $\ee^{S}$
sharp $\delta$-functions, the individual microstates; in the matrix model the eigenvalue-instanton /
brane completion~\cite{Johnson,JohnsonExp,OkuyamaSakai}). It is what cancels the ramp's continued growth at $t_H$.
An effective-theory derivation of the plateau, formulated without reference to an ensemble, is
given in~\cite{AltlandSonner,APSVV}.

\section{The Boltzmann--Wasserstein distance and its cumulants}\label{sec:setup}
For two \emph{independent}
draws from any common ensemble, the BW distance reduces to the trace of a single covariance operator
$C$, and when the count fluctuations in the ensemble are Gaussian all of its cumulants form a closed tower $\kappa_p\propto\Tr C^p$. The gravitational evaluation of the first two cumulants, where the double trumpet
enters, is deferred to Section~\ref{sec:var}.

\subsection{The distance and the exact identity}\label{ss:comon}
The BW distance between two theories with Hamiltonians $H_1,H_2$ on a common
$\mathcal D$-dimensional Hilbert space, at inverse temperature $\beta$, is~\cite{KeranenBW}
\begin{equation}\label{eq:bwdef}
  \mathcal W^2(\beta)=\min_{U\in\mathrm{U}(\mathcal D)}
  \Tr\big(\ee^{-\beta H_1}-U\,\ee^{-\beta H_2}\,U^\dagger\big)^2 :
\end{equation}
the least-squares mismatch between the two unnormalized thermal operators, evaluated after the
best possible unitary alignment of their eigenbases. The minimization is what makes this a
sensible distance between \emph{theories}: without it, the trace would depend on the arbitrary
relative orientation of the two eigenbases; with it, that orientation is optimized away and only
the spectra can contribute.

Expanding the square in \eqref{eq:bwdef},
\begin{equation*}
  \mathcal W^2(\beta)=Z_1(2\beta)+Z_2(2\beta)
  -2\max_U\Tr\big(\ee^{-\beta H_1}\,U\,\ee^{-\beta H_2}\,U^\dagger\big),
\end{equation*}
with $Z_i(2\beta)=\Tr\,\ee^{-2\beta H_i}$: the first two terms are $U$-independent, so minimizing
the distance means \emph{maximizing} the overlap. The maximum is a classical fact: by the von
Neumann rearrangement inequality, $\Tr(AUBU^\dagger)$ is largest when the eigenvalues of $A$ and
$B$ are paired in matching order: largest weight with largest weight, i.e.\ lowest energy with
lowest energy. Denoting the ordered eigenvalues of each theory by $E^{(i)}_n$ (with $E_1^{(i)}\le E_2^{(i)}\le E_3^{(i)}\le...$) and defining $a_n=\ee^{-\beta E^{(1)}_n}$, $b_n=\ee^{-\beta E^{(2)}_n}$ gives the maximum $\max_U\, \Tr(AUBU^\dagger) = \sum_n a_n b_n \equiv C_{\rm max}(\beta)$. This gives the perfect-square form
\begin{equation}\label{eq:bwtwoforms}
  \mathcal W^2(\beta)=Z_1(2\beta)+Z_2(2\beta)-2\,C_{\max}(\beta)=\sum_n\big(a_n-b_n\big)^2,
\end{equation}
the statement that for one-dimensional optimal transport the monotone coupling is
optimal~\cite{Villani} (for genuinely quantum formulations of optimal transport see~\cite{DePalmaTrevisan,DePalmaTrevisanNotes}; a different use of Wasserstein geometry in holography appears in~\cite{HashimotoTanahashi,HashimotoTanahashiYoshida}: transport between phase-space representations of individual states \emph{within} one system, the resulting space conjectured to play the role of the emergent bulk). In words: the optimal $U$ compares the two spectra \emph{level by level},
the $n$-th lowest of one draw against the $n$-th lowest of the other, and the distance is the
Boltzmann-weighted sum of the squared level mismatches. The fact that the BW distance is a genuine metric in the space of spectra is immediate from the vector $\ell^2$ norm form of (\ref{eq:bwtwoforms}). 

Now let $H_1,H_2$ be \emph{independent, identically distributed} draws from a common ensemble
$\langle\,\cdot\,\rangle$ (a disorder average, or the gravitational ensemble). The average of
\eqref{eq:bwtwoforms} is then immediate: independence factorizes the cross term,
$\langle a_nb_n\rangle=\langle a_n\rangle\langle b_n\rangle$, and identical distribution equates
the marginals, $\langle a_n^k\rangle=\langle b_n^k\rangle$, so
\begin{equation}\label{eq:exactid}
  \Wbar=\sum_n\big\langle(a_n-b_n)^2\big\rangle=2\sum_n\Var\!\big(\ee^{-\beta E_n}\big) .
\end{equation}
This is exact, with no perturbative input, only the assumption that the draws are i.i.d.: the mean self-distance is
twice the summed variance of the rank-ordered Boltzmann weights. The per-level statistics entering
here --- the means and variances of the individual low-lying levels --- are exactly what
Johnson's Fredholm-determinant technology computes for a non-perturbative completion of
JT~\cite{JohnsonFred,JohnsonMicro}, there in service of the quenched free energy;
\eqref{eq:exactid} reads the same data as a distance.

\paragraph{Where the second boundary comes from.} The observable \eqref{eq:bwdef} is a single
trace, and its semiclassical avatar in the companion paper is correspondingly a single-boundary
geometry, the Schwinger--Keldysh disk computing $C_{\max}$~\cite{KeranenBW}; yet this paper
computes it from the double trumpet, a two-boundary amplitude. There is no contradiction: the
number of traces is tied to the topology of the spacetimes computing an observable only
\emph{perturbatively}, in the genus expansion, and the BW self-distance, as a functional of the
smooth spectral data, vanishes to all orders in that expansion. Smooth corrections shift the two draws' spectra identically, the comonotone
map between identical smooth spectra degenerates to the identity, and
$\Wbar=\langle Z(2\beta)\rangle+\langle Z(2\beta)\rangle-2\langle Z(2\beta)\rangle=0$. An
observable invisible to the genus expansion is under no obligation to obey its boundary counting,
and the first non-vanishing contribution indeed violates it: the plateau-regulated cylinder of
Section~\ref{sec:var}, which renders $\Wbar$ a non-analytic function of the genus expansion parameter $e^{-S_0}$. It takes two boundaries to know a variance.\footnote{The eigenbrane
construction of~\cite{BMV} makes the fluctuation content tangible: fixing the individual levels
with eigenbrane pairs would set $\mathcal W^2=0$ draw by draw: the distance measures precisely
the fluctuation the branes would remove.}

\subsection{The continuum representation}\label{ss:cont}
Equation \eqref{eq:exactid} is a rank sum of the variance of $\ee^{-\beta E_n}$; two
short steps turn it into a continuum representation. Both spectra fluctuate about the common mean staircase
$\{\bar E_n\}$, defined by $\bar n(\bar E_n)=n$, or through the spectral density as $\bar n(\bar E_n) = \int_{E_0}^{\bar{E}_n} dE' \bar{\rho}(E')$. Writing
$E_n^{(i)}=\bar E_n+\delta E_n^{(i)}$, $\mu_n\equiv\ee^{-\beta\bar E_n}$, and linearizing
the weight in the small displacement $\delta E\sim1/\bar\rho$,
\begin{equation}\label{eq:linsteps}
  a_n-b_n\simeq-\beta\,e^{-\beta \bar{E}_n}\,(\delta E_n^{(1)}-\delta E_n^{(2)})\;\Longrightarrow\;\;
  \mathcal W^2\simeq\beta^2\sum_ne^{-2\beta \bar{E}_n}\,(\delta E_n^{(1)}-\delta E_n^{(2)})^2.
\end{equation}
When the energy levels fluctuate from one ensemble member to another, the count function must also fluctuate to keep the rank of the eigenvalue $E_n=\bar{E}_n + \delta E_n$ at $n$
\begin{equation}
n = \bar{n}(\bar{E}_n+\delta E_n) + \delta n(\bar{E}_n+\delta E_n) \approx \bar{n}(\bar{E}_n) + \bar{\rho}(\bar{E}_n)\delta E_n  + \delta n(\bar{E}_n),
\end{equation}
and using $\bar{n}(\bar{E}_n) = n$ leads to $\delta E_n \approx - \delta n(\bar{E}_n)/\bar{\rho}(\bar{E}_n)$.
Substituting to (\ref{eq:linsteps}) leads to 
\begin{equation}
 \mathcal W^2\simeq\beta^2\sum_ne^{-2\beta \bar{E}_n}\,\frac{(n_1(\bar{E}_n)-n_2(\bar{E}_n))^2}{\bar{\rho}(\bar{E}_n)^2},
 \end{equation}
 where we used the fact that $\delta n_i(\bar{E_n})$ share the same mean staircase $\bar{n}$ that cancels from their difference $\delta n_1 - \delta n_2 = n_1 - n_2$.
Trading the rank sum for an energy integral, $\sum_n=\int\bar\rho\,\dd E$ (one
level per unit $\bar n$), turns the random variable $\mathcal W^2$ itself into a quadratic
functional of a single fluctuation field,
\begin{equation}\label{eq:cont}
  \mathcal W^2(\beta)\;\simeq\;\beta^2\!\int\!\dd E\;\frac{\ee^{-2\beta E}}{\bar\rho(E)}\,\Delta n(E)^2,
  \qquad \Delta n(E)\equiv n_1(E)-n_2(E),
\end{equation}
the difference of the two draws' counting functions ($n_i(E)$ = number of states below $E$). 
Using the fact that $n_1$ and $n_2$ are independent draws from the ensemble, $\langle n_1 n_2\rangle = \langle n_1\rangle \langle n_2\rangle = \langle n \rangle^2$ and $\langle n_i n_i\rangle = \langle n n\rangle$ leads to
\begin{equation}\label{eq:Gammadef}
  \big\langle\Delta n(E)\,\Delta n(E')\big\rangle = \langle (n_1(E) - n_2(E))(n_1(E') - n_2(E'))\rangle=2\,\big\langle n(E)\,n(E')\big\rangle_{\rm c},
\end{equation}
which we will use later.

\subsection{The covariance operator and the cumulant tower}\label{ss:rig}\label{ss:cumulants}
Taking the ensemble expectation value of \eqref{eq:cont} and identifying
$\langle n(E)^2\rangle_c = \Var \,n(E) =\Sigma^2(E)$ as the \emph{number variance},
\begin{equation}\label{eq:rigform}
  \Wbar=2\beta^2\!\int\!\dd E\;\frac{\ee^{-2\beta E}}{\bar\rho(E)}\;\Sigma^2(E)\;=\;2\beta^2\,\Tr C,
\end{equation}
where the second form names the object that controls every cumulant: the covariance
operator $C$ on $L^2(\dd E)$, with symmetric kernel
\begin{equation}\label{eq:Cop}
  C(E,E')=\frac{\ee^{-\beta(E+E')}}{\sqrt{\bar\rho(E)\,\bar\rho(E')}}\;\big\langle n(E)\,n(E')\big\rangle_{\rm c}.
\end{equation}
It is the count correlator $\langle n\,n\rangle_{\rm c}$ of \eqref{eq:Gammadef} dressed by the Boltzmann
weight that selects the thermal shell; the $1/\sqrt{\bar\rho}$ factors are positional, turning count
fluctuations into the level displacements the optimal-transport (comonotone) map moves. Its diagonal is
$C(E,E)=(\ee^{-2\beta E}/\bar\rho)\,\Sigma^2(E)$, so the integral is $2\beta^2\Tr C$; its eigenmodes are
the principal axes of the theory cloud (Section~\ref{sec:geom}).

The counting function, and thus $\Delta n$ of \eqref{eq:cont}, is an asymptotically Gaussian field. This follows from the central
limit theorem for determinantal linear statistics \cite{CostinLebowitz,Soshnikov,Johansson}, together with the
joint CLT for eigenvalue positions \cite{Gustavsson}.
Since $\mathcal W^2$ is a quadratic form in the Gaussian field, Wick's
theorem makes \emph{every} cumulant a single trace of $C$,
\begin{equation}\label{eq:necklace}
  \kappa_p(\mathcal W^2)\approx(p-1)!\,2^{2p-1}\,\beta^{2p}\,\Tr\!\big(C^p\big)\;.
\end{equation}
Diagrammatically $\Tr C^p$ is a closed \emph{necklace of $p$ kernels}: $p$ thermal beads
$\ee^{-2\beta E}/\bar\rho$ on a ring, linked by $p$ count correlators $\langle n\,n\rangle_{\rm c}$
(Fig.~\ref{fig:necklace}).

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/bw_necklace.pdf}
\caption{The cumulants of $\mathcal W^2$ as traces of the covariance operator $C$. Each vertex is a
factor of $\mathcal W^2$ (an energy integral against the thermal weight $\ee^{-2\beta E}/\bar\rho$),
and each link is a connected number-fluctuation correlator $\langle n(E)\,n(E')\rangle_{\rm c}$, the Wick
contraction of two $\Delta n$ fields. (a)~The mean $\kappa_1=2\beta^2\Tr C$ is a single self-contracted
kernel. (b)~The variance $\kappa_2=8\beta^4\Tr C^2$ is two kernels joined by two correlators. (c)~The
$p$-th cumulant $\kappa_p\propto\Tr C^p$ is a closed ring of $p$ kernels linked by $p$ correlators.}
\label{fig:necklace}\end{figure}

\paragraph{Validity.} Three approximations enter \eqref{eq:linsteps}--\eqref{eq:cont}, all
controlled at the dominant energies: the weight linearization drops $O(\beta/\bar\rho)$; the
rank-sum-to-integral step is accurate to $O(1/\bar n)$; and the smooth density $\bar\rho$ is frozen
at its mean. One correction in this class can be identified: the distance is built from
the \emph{level-position} variance $\bar\rho^2\,\Var(E_n)$, which the continuum representation
replaces by the \emph{count} variance $\Sigma^2$. The two agree at leading logarithm but differ by
a constant, $\bar\rho^2\,\Var(E_n)=\Sigma^2-\tfrac1{12}$: heuristically, the $1/12$ is what the
fractional part of an integer-valued count, uniform and decoupled from the smooth part up to
corrections expected to be exponentially small in $\Sigma^2$, contributes to $\Sigma^2$; we have
not derived it, but it is what GUE measures ($0.085\pm0.004$, App.~\ref{app:gue}). It is
immaterial wherever only the leading logarithm is kept, and it matters exactly where the additive
constants do: the finite-$N$ comparison of App.~\ref{app:gue} and the constant quoted in
Section~\ref{ss:shape}. Because the distance is set by the \emph{positional} fluctuations of individual
levels, the coherent breathing of $\bar\rho$ is a parametrically separate effect: reinstating it
corrects the level-position variance by a connected three-level term (a pair of pants
$\langle\rho\rho\rho\rangle_{\rm c}$) and a two-cylinder term; a power counting using the exact
$Z_{0,3}$ amplitude shows both to be exponentially suppressed relative to the leading rigidity,
with the weakest suppression coming from the spectral threshold, far below the accuracy at which
we work. (That estimate is a statement about the matrix-model ensemble; a
\emph{microscopic} disorder ensemble also carries smooth-density fluctuations that are
only power-law small in the number of couplings (parametrically larger than any of these), and
these must be unfolded away before comparing with the wormhole predictions, Section~\ref{ss:sykmain}.)
Finally, the Gaussian (Wick) step is underwritten by the central limit theorems cited above; its
accuracy is logarithmic rather than exponential (the higher cumulants of $\delta n$ saturate at
finite Fisher--Hartwig constants, quantified in Section~\ref{ss:dtsq}), and it degrades at the soft
spectral edge, where the lowest levels obey Tracy--Widom~\cite{TracyWidom} rather than Gaussian
statistics, the operative caveat of the low-temperature regime (Section~\ref{sec:airy}).

\section{The first two cumulants in gravity}\label{sec:var}
We now evaluate the first two cumulants of the BW distance for the gravitational ensemble. The only input is the connected
density correlator which fixes the count correlator $\langle n\,n\rangle_{\rm c}$, hence the operator $C$
of \eqref{eq:Cop}: its trace is the mean (Section~\ref{ss:value}), the trace of its square the variance
(Section~\ref{ss:dtsq}). We begin with the number variance $\Sigma^2=\langle n(E)\,n(E)\rangle_{\rm c}$, the diagonal of $C$.

The logic, summarized in Fig.~\ref{fig:meanvar}, runs in three steps. First, the number variance
is a windowed time integral of the form factor, so the double trumpet fixes it up to the
coincident-energy region, where the plateau takes over:
$\Sigma^2\simeq\frac{1}{2\pi^2}\ln\bar n$ (Section~\ref{ss:ff}). Second, feeding this into
\eqref{eq:rigform} gives the mean, $\Wbar\sim S_0\,\ee^{-S_0}$. Third, the variance is the same correlator squared, and needs no plateau cutoff at leading order, so it carries no factor of $S_0$ (Section~\ref{ss:dtsq});
the mismatch between the two is what later drives the growth of the effective dimension
(Section~\ref{sec:geom}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{draft_figs/bw_mean_var_anatomy_v2.pdf}
  \caption{Mean versus variance of the BW distance (schematic). The mean
  $\Wbar\sim S\,\ee^{-S}$ is \emph{one} power of the connected correlator (one double trumpet,
  i.e.\ the ramp) regulated by the spectral discreteness (the plateau). The variance
  $\Var(\mathcal W^2)\sim\ee^{-2S}$ is its entrywise \emph{square} (two double trumpets), whose
  leading (Wick) term is built from the ramp alone and needs no plateau cutoff (Section~\ref{ss:dtsq}
  for the finite discreteness corrections). Their ratio sets the effective dimension,
  $\Deff\sim S^2$.}
  \label{fig:meanvar}
\end{figure}

\subsection{Number variance and the spectral form factor}\label{ss:ff}
The diagonal of $C$ is the number variance $\Sigma^2(\bar E_n)=\Var \,n(\bar E_n)$.
Taking the window from the bottom of the spectrum up to $E$, it is the double integral of the connected density--density correlator,
\begin{equation}\label{eq:Sig2BWint}
  \Sigma^2(E)=\int_0^{E}\!\!\!\int_0^{E}\dd E_1\,\dd E_2\;
  \big\langle\rho(E_1)\rho(E_2)\big\rangle_{\rm c}.
\end{equation}
This is where gravity enters: the connected
correlator $\langle\rho\rho\rangle_{\rm c}$ is exactly what the two-boundary path integral
computes: the double trumpet \eqref{eq:DT}, equivalently \eqref{eq:rhorho}. At the level of
the perturbative wormhole, the BW distance is then nothing but a double energy integral of the
double trumpet.

\paragraph{The coincident-energy singularity.} Taken at face value, however,
\eqref{eq:Sig2BWint} on the double trumpet diverges: the ramp $-1/2\pi^2(E_1-E_2)^2$ in
\eqref{eq:rhorho} is non-integrable as $E_1\to E_2$. The divergence is spurious: it is cut
off by the spectral discreteness, the \emph{plateau} of the form factor, which is
non-perturbative in $\ee^{-S}$ and invisible in the smooth double trumpet on its own. So the
double trumpet hands us the correlator immediately, but treating it \emph{precisely} requires
supplying the plateau as a coincident-energy regulator. There is no tension with the all-orders
vanishing of Section~\ref{ss:comon}: an observable that vanishes identically order by order can
surface in the expansion only through an expression the expansion cannot evaluate on its own, and
the non-integrable coincident-energy singularity is precisely that signal, resolved by the
non-perturbative plateau.

\paragraph{The form factor, exactly.} An illustrative way to handle the singularity is to pass to the
time domain, where the discreteness is just the statement that the form factor stops growing beyond
the Heisenberg time. Write the connected correlator as the inverse transform of the local form
factor \eqref{eq:sff}, 
\begin{equation}
\Sigma^2 = \int_0^E d\bar{E}\int_{-a(\bar{E})}^{a(\bar{E})} \dd\omega \langle\rho(\bar{E}+\omega/2)\rho(\bar{E}-\omega/2)\rangle_{\rm c}=\int_0^E d\bar{E}\int_{-a(\bar{E})}^{a(\bar{E})}\dd\omega \int\frac{\dd t}{2\pi}\,\ee^{-i\omega t}\,\mathcal K(\bar E,t)
\end{equation}
with $\bar E=\tfrac12(E_1+E_2)$, $\omega=E_1-E_2$. In the mean/difference variables the square integration region
$E_{1,2}\in[0,\bar E_n]$ becomes a diamond: $\bar E$ runs across the window while
$|\omega|\le a(\bar E)\equiv2\min(\bar E,\,\bar E_n-\bar E)$; here $a(\bar E)$ is simply twice
the distance from $\bar E$ to the nearer window edge. The $\omega$-integral is then elementary,
$\int_{-a}^{a}\dd\omega\,\ee^{-i\omega t}=2\sin(at)/t$, leaving a single mean-energy integral across the window, with both
window edges intact:
\begin{equation}\label{eq:master}
  \Sigma^2(E)=\int_{-\infty}^{\infty}\frac{\dd t}{2\pi}\int_{0}^{E}\dd\bar E\;
  \frac{2\sin\!\big(a(\bar E)\,t\big)}{t}\;\mathcal K(\bar E,t),\qquad a(\bar E)=2\min(\bar E,\,E-\bar E).
\end{equation}
This is the general relation between the number variance and the spectral form factor.\footnote{The relation between
the number variance and the form factor is itself classical in random-matrix theory: the rigidity as
a windowed time integral of the form factor goes back to Berry's semiclassical analysis~\cite{Berry85}
and the Dyson--Mehta statistics~\cite{Mehta}, and its classic dynamical application is the number
variance of disordered metals computed from the diffusive form factor~\cite{AS};
\eqref{eq:master} is its finite-window form with both window edges kept.}

\paragraph{The window splits at its midpoint.} The window enters \eqref{eq:master} only through
$a(\bar E)$, twice the distance to the \emph{nearer} edge, so the integral splits exactly at
the midpoint into two halves. The two halves see very
different physics: the upper half sits deep in the spectrum, while the lower half rides on the
spectral threshold. We take them in turn.

\paragraph{Upper half: freezing the form factor.} In the upper half $a=2(E-\bar E)$, and the only
obstacle to doing the $\bar E$-integral outright is the $\bar E$-dependence of $\mathcal K$. We can trade
it for a derivative: integrating by parts with the antiderivative anchored at the midpoint,
$U(\bar E,t)=\int_{E/2}^{\bar E}\dd\bar E'\;2\sin\!\big(2(E-\bar E')t\big)/t
=\big[\cos\!\big(2(E-\bar E)t\big)-\cos(E\,t)\big]/t^2$ with $U(E/2,t)=0$,
\begin{equation}\label{eq:fejer}
  \Sigma^2_{\rm upper}=\int\frac{\dd t}{2\pi}\;\frac{1-\cos(E\,t)}{t^2}\;\mathcal K(E,t)
  \;-\;\int\frac{\dd t}{2\pi}\int_{E/2}^{E}\dd\bar E\;U(\bar E,t)\,
  \partial_{\bar E}\mathcal K(\bar E,t).
\end{equation}
The first term is a time integral of the spectral form factor weighted by the \emph{Fej\'er kernel} $(1-\cos E\,t)/t^2$. The interesting physics lives in the first term while the second term from integration by parts results in non-universal order one corrections.\footnote{Quantitatively:
on the plateau $\partial_{\bar E}\mathcal K=\bar\rho'(\bar E)$ and $|U|\le2/t^2$, bounding the
drift piece by $\frac{1}{2\pi^2}\ln[\bar\rho(E)/\bar\rho(E/2)]$, an $O(1)$ constant with no
factor of $S$, both densities carrying the same $\ee^{S_0}$. The Thouless-scale piece,
$\partial_{\bar E}\mathcal K=|t|J_1(2\bar E|t|)/2\pi\bar E$ from \eqref{eq:Kexact}, converges
absolutely against $U$ and is likewise $O(1)$.}

\paragraph{The ramp diverges; the plateau is the cutoff.} Evaluating the boundary term on the ramp
alone exposes the physics:
\begin{equation*}
  \int\frac{\dd t}{2\pi}\,\frac{1-\cos( E\,t)}{t^2}\,\frac{|t|}{2\pi}
  =\frac{1}{2\pi^2}\int_0^\infty\frac{1-\cos(E\,t)}{t}\,\dd t
\end{equation*}
while the oscillatory cosine piece decays at late times, the non-oscillating $\int \dd t/t$ diverges logarithmically. The $1/t$ tail is the announcement that the smooth ramp
cannot by itself answer a counting question about discrete levels; the divergence is cut off
precisely by the plateau at the Heisenberg time $t_H=2\pi\bar\rho(E)$, the coincident-energy
regulator of \eqref{eq:rampplateau} doing its job. With the ramp below $t_H$ and the plateau
above, the two regions are additive and elementary,
\begin{align}
  \Sigma^2_{\rm ramp}&=\frac{1}{2\pi^2}\!\int_0^{t_H}\!\frac{1-\cos(E\,t)}{t}\,\dd t
  =\frac{1}{2\pi^2}\big[\ln(2\pi\bar n)+\gamma-\mathrm{Ci}(2\pi\bar n)\big],\label{eq:rampint}\\[2pt]
  \Sigma^2_{\rm plateau}&=\frac{\bar\rho}{\pi}\!\int_{t_H}^\infty\!\frac{1-\cos( E\,t)}{t^2}\,\dd t
  =\frac{1-\cos(2\pi\bar n)}{2\pi^2}+\frac{\bar n}{\pi}\Big(\frac{\pi}{2}-\mathrm{Si}(2\pi\bar n)\Big),\label{eq:platint}
\end{align}
both at $E\,t_H=2\pi\bar n$, with $\bar n\equiv E\,\bar\rho(E)$ the frozen-density
count (equal to the true $\bar n(E)$ up to an $O(1)$ factor, absorbed in the additive constant
below), the logarithm and its argument coming from the ramp, the additive constant from the plateau.
For what follows the $\ln \bar{n} \propto S_0$ piece in (\ref{eq:rampint}) is the main interesting one
as it is much larger than any order one corrections.

\paragraph{Lower half: the threshold is silent.} In the upper half the ramp/plateau parts are enabled by the upper limit of the $\bar{E}$ integral at $\bar{E}=E$ which, together with the ramp, gives rise to the non-oscillating $1/t$ term. 
In the lower half, the analogous non-oscillating piece would come from the opposite edge
$\bar{E}=0$, but there the ramp would need times larger than the Thouless time
$\sim1/\bar{E}\rightarrow\infty$: the same boundary mechanism as in the upper half cannot give
rise to a $\log$ term.

There is a second possible mechanism, distinct from the boundary term: the $t$-integral at fixed
$\bar E$ could produce a contribution proportional to $1/\bar E$, whose $\bar{E}$-integral would
then accumulate a $\log$ divergence at the lower limit $\bar E=0$, cut off only by the
discreteness of the lowest levels. To rule this out we calculate the $t$ integral explicitly in
JT. Using the exact form factor \eqref{eq:Kexact},
$\mathcal K(\bar E,t)=\frac{|t|}{2\pi}F(2\bar E|t|)$ with
$F(\lambda)=\int_0^\lambda J_0(s)\,\dd s-J_1(\lambda)$, and substituting $u=2\bar E t$, the
$\bar{E}$ integrand in the lower window becomes
\begin{align}\label{eq:lowershell}
  \frac{\dd\,\Sigma^2}{\dd\bar E}\bigg|_{\rm lower}
  &=\int_{-\infty}^{\infty}\frac{\dd t}{2\pi}\,\frac{2\sin(2\bar E t)}{t}\,\mathcal K(\bar E,t)
  =\frac{1}{2\pi^2\bar E}\int_0^\infty\!\dd u\;\sin u\;F(u)\nonumber\\
  &=\frac{1}{2\pi^2\bar E}\int_0^\infty\!\dd u\;\frac{\cos u\,J_1(u)}{u}=0 ,
\end{align}
the second step integrated by parts ($F(0)=0$, $F'(u)=J_1(u)/u$; the boundary term oscillates
about zero since $F\to1$). The last step is a classical discontinuous Bessel integral,
$\int_0^\infty J_1(u)\cos(bu)\,\dd u/u=\sqrt{1-b^2}$ for $b\le1$ \cite{GR}, evaluated at
$b=1$.\footnote{Two finite-$t_H$ details, neither disturbing the conclusion. First, the physical
form factor plateaus at the local Heisenberg time, truncating the $u$-integral at
$u_H=2\bar E t_H$: the truncation leaves $-\cos(u_H)/2\pi^2\bar E$, while the plateau region
contributes $\frac{2\bar\rho}{\pi}\big[\frac{\pi}{2}-\mathrm{Si}(u_H)\big]=+\cos(u_H)/2\pi^2\bar E$
up to $O(\ee^{-S})$: the same oscillation, cancelling. Second, the integration by parts is
justified by damping the integrand with $\ee^{-\epsilon u}$: the boundary term then vanishes
exactly for every $\epsilon>0$, and the surviving integrand is $O(u^{-3/2})$ (the
$u^{-1/2}$ tails inside $J_1(u)/u=\frac12[J_0+J_2]$ cancel), hence absolutely convergent
uniformly in $\epsilon$, and continuous in $b$ through $b=1$.} A non-zero value here would have
produced precisely such a $\log$; as we have explicitly seen, this does not happen in JT.

\paragraph{The number variance.} The number variance is therefore carried by the
window's upper edge alone: summing \eqref{eq:rampint} and \eqref{eq:platint},
\begin{equation}\label{eq:Sig2BW}
  \Sigma^2(\bar E_n)=\frac{1}{2\pi^2}\big[\ln(2\pi\bar n)+\gamma+1\big]+\dots\;\simeq\;\frac{1}{2\pi^2}\ln\bar n(\bar E_n),
\end{equation}
the dots collecting the additive constants above (in any case not universal, since at the
threshold the statistics are Airy rather than sine-kernel), and only the leading logarithm is
used in what follows.\footnote{The sharp ramp/plateau split fixes the additive constant only
approximately. Cutting the coincident-energy logarithm of \eqref{eq:numcov} at
$\delta E=1/2\pi\bar\rho$ gives the logarithm $\ln(8\pi\bar n)$; the additive $\gamma+1$ is the
separate sine-kernel counting constant. The GUE measurement of App.~\ref{app:gue} lands on the
combination ($c_0=3.7\pm0.2$ measured against $\gamma+1+3\ln2\simeq3.66$ in the variables used
there).} One bookkeeping remark for readers who know the random-matrix literature: a
window with \emph{both} edges in the interior of the spectrum receives the same logarithm from
each of its two fluctuating edges (the classical number variance of Dyson and Mehta
\cite{Mehta}), while \eqref{eq:Sig2BW} is the single-edge (index) variance \cite{Gustavsson},
because our window's lower edge is nailed to the threshold.

\subsection{The mean distance: \texorpdfstring{$\Wbar\sim S_0\,\ee^{-S_0}$}{W2 ~ S0 exp(-S0)}}\label{ss:value}
With the number variance \eqref{eq:Sig2BW} in hand the integrals can be done.
Inserting \eqref{eq:Sig2BW} and using that the logarithm is dominated by its leading term,
$\ln\bar n(E)\simeq S(E)$ (the microcanonical entropy),
\begin{equation}\label{eq:Wentropy}
  \Wbar(\beta)=2\beta^2\!\int_0^\infty\!\dd E\;\frac{\ee^{-2\beta E}}{\bar\rho(E)}\,\Sigma^2(E)\simeq\frac{\beta^2}{\pi^2}\int_0^\infty\!\dd E\;
  \frac{S(E)}{\bar\rho(E)}\,\ee^{-2\beta E}\end{equation}
With the Schwarzian disk density
$\bar\rho(E)=\frac{\ee^{S_0}}{2\pi^2}\sinh(2\pi\sqrt E)$\footnote{A convention note:
SSS~\cite{SSS} normalize $\bar\rho=\ee^{S_0}\sinh(2\pi\sqrt E)/4\pi^2$, so our $S_0$ is theirs
minus $\ln2$. Nothing depends on the choice: the cylinder \eqref{eq:DT} is $S_0$-independent, and
$S_0$ enters only through $\bar\rho$.} and $S(E)\simeq S_0$
\begin{equation}\label{eq:JTvalue}
  \Wbar(\beta)\simeq2\beta^2\,J(\beta) S_0 \ee^{-S_0},\qquad
  J(\beta)=\int_0^\infty\!\dd E\;\frac{\ee^{-2\beta E}}{\sinh(2\pi\sqrt E)},
\end{equation}
with $J$ a convergent $O(1)$ integral. Crucially, the integrand carries
the \emph{reciprocal} density $1/\bar\rho\propto1/\sinh(2\pi\sqrt E)$, the mean level
spacing, so it is dominated not by the thermal energy but by the \emph{bottom} of the
spectrum: the square-root edge makes the integrand $\sim1/(2\pi\sqrt E)$ near threshold
(integrable), and the weight piles up at low-lying order one energies $E\sim1/(2\pi)^2$. The temperature sets only a soft upper cutoff. Only when $\beta$ grows past the exponentially large scale
$\ee^{2S_0/3}$ does the Boltzmann factor squeeze the weight down to the threshold, where the
smooth double trumpet \eqref{eq:rhorho} must be completed by the Airy/Tracy--Widom edge and the
distance crosses over to a ground-state-dominated regime which we study separately in section \ref{sec:airy}.

\paragraph{Uncorrelated levels: the integrable comparison.} It is worth pausing on what the same integral gives when the levels are \emph{uncorrelated}, the Poisson statistics of generic integrable spectra
\cite{BerryTabor}. The energy states behave as if they were independent draws from a common distribution. The probability for a state at $[E, E+\Delta E]$ to be occupied is $\bar\rho(E)\,\Delta E$ independent of other states. Thus, dividing the window into $M$ cells of width $\Delta E$, one can model the number of states with
\begin{equation}
n(E) = \sum_{i=1}^M X_i
\end{equation}
where $X_i$ are independent Bernoulli random variables taking values 0 (unoccupied) with probability $1-\bar\rho(E_i)\,\Delta E$ or 1 (occupied) with probability $\bar\rho(E_i)\,\Delta E$.
The number expectation value is then
\begin{equation}
\langle n(E) \rangle = \sum_{i=1}^M \langle X_i \rangle = \sum_{i=1}^M \bar\rho(E_i)\,\Delta E \;\rightarrow\; \bar n(E),
\end{equation}
where we used $\langle X_i\rangle = \rm{Prob}(X_i = 1)$.
The number variance then becomes
\begin{equation}
\langle n(E)^2\rangle_c = \sum_{i,j}^M (\langle X_i X_j \rangle - \langle X_i\rangle \langle X_j \rangle)
= \sum_{i}^M (\langle X_i \rangle - \langle X_i\rangle^2) \rightarrow \bar n(E),
\end{equation}
where in the last step we took the continuum limit (and neglected the $\Delta E^2$ term).
Feeding the Poisson value to the BW distance \eqref{eq:rigform}
gives an unsuppressed
\begin{equation}
\Wbar = 2\beta^2\!\int_0^\infty \dd E\;\frac{\ee^{-2\beta E}}{\bar\rho(E)}\;\bar n(E) \;\sim\; \mathcal{O}(1),
\end{equation}
 in place of $S_0\,\ee^{-S_0}$: the self-distance separates chaotic from level-uncorrelated ensembles.

\subsection{The variance: double trumpet squared}\label{ss:dtsq}
The variance is the second cumulant in (\ref{eq:necklace}) and thus, given by
\begin{equation}\label{eq:varE}
  \Var(\mathcal W^2) = 8\beta^4 \Tr C^2=8\beta^4\!\iint\!\dd E\,\dd E'\;
  \frac{\ee^{-2\beta E}\,\ee^{-2\beta E'}}{\bar\rho(E)\,\bar\rho(E')}\,
  \big[\langle n(E)\,n(E')\rangle_{\rm c}\big]^2 .
\end{equation}
The covariance $\langle n(E)\,n(E')\rangle_{\rm c}$ follows by integrating the energy-resolved cylinder \eqref{eq:rhorho} over both
counting windows, $\langle n(E)\,n(E')\rangle_{\rm c}=\int_0^{E}\!\dd E_1\!\int_0^{E'}\!\dd E_2\,
\langle\rho(E_1)\rho(E_2)\rangle_{\rm c}$. In the variables $k_i=\sqrt{E_i}$ the measure combines
with the correlator into a partial-fraction form,
\begin{equation}\label{eq:pfsplit}
  \dd E_1\,\dd E_2\;\big\langle\rho(E_1)\rho(E_2)\big\rangle_{\rm c}
  =-\frac{\dd k_1\,\dd k_2}{2\pi^2}\left[\frac{1}{(k_1-k_2)^2}+\frac{1}{(k_1+k_2)^2}\right],
\end{equation}
and both terms integrate elementarily. The coincident $(k_1-k_2)^{-2}$ singularity is handled by taking the finite part (in the Hadamard sense), whose justification is the plateau, leading to
\begin{equation}\label{eq:numcov}
  \big\langle n(E)\,n(E')\big\rangle_{\rm c}
  =\frac{1}{2\pi^2}\,\ln\frac{\sqrt E+\sqrt{E'}}{|\sqrt E-\sqrt{E'}|}\,.
\end{equation}
As a nice consistency check, the coincident divergence reproduces the number variance $\Sigma^2$ as the
log is cut at the mean spacing $\Delta E\sim\ee^{-S_0}$ and is therefore extensive in the
entropy, $\Sigma^2(E)=\tfrac{1}{2\pi^2}\ln(E\bar\rho)\sim S_0/2\pi^2$. The \emph{off-diagonal}, for a typical pair across the thermally active band, is $\tfrac{1}{2\pi^2}$ times
the $O(1)$ logarithm $\ln\frac{\sqrt E+\sqrt{E'}}{|\sqrt E-\sqrt{E'}|}$: cutoff-free, carrying
\emph{no} factor of $S_0$.

Inserting the Schwarzian density $\bar\rho=(\ee^{S_0}/2\pi^2)\sinh(2\pi\sqrt E)$
and the double-trumpet correlator \eqref{eq:numcov} into \eqref{eq:varE}, the two factors of $1/\bar\rho$
give $\ee^{-2S_0}$ and the $1/2\pi^2$'s cancel; in $k=\sqrt E$,
\begin{equation}\label{eq:JTvar}
  \Var(\mathcal W^2)\simeq8\beta^4\,I(\beta)\, \ee^{-2S_0},\qquad
  I(\beta)=\!\int_0^\infty\!\!\!\int_0^\infty\!\dd k\,\dd k'\,
  \frac{2k\,\ee^{-2\beta k^2}}{\sinh 2\pi k}\,\frac{2k'\,\ee^{-2\beta k'^2}}{\sinh 2\pi k'}\,
  \ln^2\!\frac{k+k'}{|k-k'|}.
\end{equation}

\paragraph{Beyond Wick: the discreteness constants.} As we used the leading Wick contractions to calculate the variance, it is natural to ask how large are the corrections to the Wick
tower, and where do they come from? Two statements above, Wick factorization
and the variance needing no plateau, hold at leading order only. The counting field (and thus $\Delta n$) is Gaussian
only in a weak sense: its variance grows, $\Sigma^2\sim S_0/2\pi^2$,
while its higher cumulants saturate at finite \emph{universal} constants, fixed by the
Fisher--Hartwig asymptotics of counting determinants \cite{DeiftItsKrasovsky,AbanovIvanovQian}. For
a window with bulk (sine-kernel) endpoints the generating function is Gaussian times Barnes
$G$-functions \cite{AbanovIvanovQian}, so the tower of constants is odd zeta values; the first is
\begin{equation}\label{eq:FHk4}
  \kappa_4\big(n(E)\big)\;\xrightarrow{\;\bar n\to\infty\;}\;-\frac{24\,\zeta(3)}{(2\pi)^4}\simeq-0.0185,
\end{equation}
which we have confirmed in GUE counting statistics. These constants originate in the oscillatory part of the kernel, the same
discreteness sector as the plateau. The plateau therefore does not decouple from the higher
cumulants after all: it stops being a \emph{regulator} (the variance is finite without it) and
becomes a finite \emph{corrector}, contributing to $\Var(\mathcal W^2)$ at the same $\ee^{-2S_0}$
order as the two-cylinder term, suppressed only by the smallness of the constants themselves:
standardized against the growing number variance, the field's non-Gaussianity falls off as
$1/S_0^2$, a power, not an exponential. In the cases measured in GUE in Appendix \ref{app:gue} the corrections shift the variance of $\mathcal{W}^2$ at the few-percent level, a numerically fairly small effect (we refer the reader to the Appendix for details). While understanding these effects in gravity would be very interesting, we will neglect them in what follows, as they do not change our qualitative results.

\paragraph{Relation to the mathematical transport literature.} With both cumulants in hand it is
worth recording what was already known. The scaling of the \emph{mean} Wasserstein distance is classical in the
probability literature: for Wigner/GUE matrices the expected $W_2^2$ distance between
the empirical spectral measure and the semicircle law is bounded by $C\ln N/N^2$ (the rigidity
logarithm over the squared density), built from exactly the Gustavsson-type eigenvalue
variances used here \cite{Dallaporta} (proven as an upper bound, which those variances saturate);
and for ensembles with concentrated entries the distance concentrates around its mean at the
finer scale $\sim\!1/N$ \cite{MeckesMeckes}, so the mean is the whole story at leading order.
Equation \eqref{eq:JTvalue} is the Boltzmann-weighted, unnormalized analogue of that
statement, with $\ee^{S_0}$ in place of $N$. What is added in this paper is the gravitational
identification (the correlator is the double trumpet, the logarithm's cutoff the plateau),
together with the variance, the $S_0$-mismatch between the two cumulants, and the ensemble
geometry built on it in Section~\ref{sec:geom}.

\section{Geometry of the ensemble}\label{sec:geom}
Sections~\ref{sec:setup}--\ref{sec:var} reduced the cumulants of $\mathcal W^2$ to traces of the
transport covariance operator $C$ of \eqref{eq:Cop}, with the mean and variance
$\Wbar=2\beta^2\Tr C$, $\Var=8\beta^4\Tr C^2$ evaluated for the double trumpet. This section reads off
the \emph{geometry} the same $C$ encodes: the size, principal axes, and concentration of the
ensemble seen as a point cloud, including the relative spread (effective dimension) that sets its
self-averaging.

\subsection{Flatness, typical separation and width}\label{ss:size}
\paragraph{Flatness.} Each ensemble member is a point in $\mathbb{R}^L$ ($L$ being the dimensionality of the Hilbert space) with coordinate $e^{-\beta E_n}$. The BW metric is the flat $\ell^2$ metric on this space.

\paragraph{Typical separation.} $\sqrt{\Wbar}\sim\sqrt{S_0}\,\ee^{-S_0/2}$: an exponentially
tight cluster against the points' own norm, $|\mathbf a|^2=Z(2\beta)\sim\ee^{S_0}$.

\paragraph{Width and self-averaging.}\label{ss:spread} 
The width of the cloud (averaged over all directions in $\mathbb{R}^L$) is simply the standard deviation
\begin{equation}
 \Delta \mathcal{W}^2 \equiv \sqrt{\Var(\mathcal W^2)} = \sqrt{8\beta^4\Tr C^2} \sim \ee^{-S_0},
 \end{equation}
 where we used the scaling in (\ref{eq:JTvar}).
 When drawing a typical theory pair from the ensemble, their squared distance typically lies in the range
 $\Wbar \pm \Delta \mathcal{W}^2 = S_0\,\ee^{-S_0}\,(1\pm S_0^{-1})$. So in other words, as $S_0\rightarrow\infty$ the typical value of the distance is close to the mean in units of the mean, i.e. it is self averaging. This is in contrast with the spectral form factor from which the BW distance is built, which is known to not self average \cite{Prange}. So the typical ensemble members do not converge to the same spectral form factor as $S_0\rightarrow\infty$, while they do converge to the same BW distance.

\subsection{Principal modes: how the spectra of the ensemble members differ}\label{ss:modes}

Take two random ensemble members, points in $\mathbb{R}^L$
\begin{equation}
\mathbf{a} = e^{-\beta \mathbf{E}^{(1)}}, \quad \mathbf{b} = e^{-\beta \mathbf{E}^{(2)}}.
\end{equation}
These can differ in any of the $L$ directions. For example they might only differ in one or a few directions (eigenvalues). Or they might differ by some smooth fluctuation shared by many energies. Next, we will find what the shape of the typical differences is. Rather than working with the discrete eigenvalues, the same information can be organized in the continuum by saying that the two theories have different densities of states $\rho_1(E)$ and $\rho_2(E)$ differing by $\Delta \rho(E) = \rho_1(E) - \rho_2(E)$. So a single energy difference would be a local peak in $\Delta \rho(E)$ around the differing energy, while a smooth collective difference in many states would be a smooth fluctuation.  As we have seen, the natural variable for the BW distance is not necessarily the density but the count variable $n(E) = \int_0^E dE' \rho(E')$; we therefore characterize the difference between the theories through the number difference
\begin{equation}
\Delta n(E) = \int_0^E dE'(\rho_1(E') - \rho_2(E')).
\end{equation}
The number difference can be expanded in terms of modes as 
\begin{equation}
\Delta n(E) = \sum_m c_m \varphi_m(E),
\end{equation}
where $c_m$ are random numbers (approximately Gaussian \cite{Gustavsson}) that depend on the theory pair we have drawn from the ensemble, while $\varphi_m(E)$ is a basis of modes, unspecified at this point. What is the basis of modes in which the geometry of the cloud of ensemble members is most clear? The answer is provided by principal component (Karhunen--Lo\`eve) analysis \cite{Karhunen,Loeve}. If we choose the modes $\varphi_m(E) = \chi_m(E)/\sqrt{w(E)}$ where $\chi_m$ diagonalize the operator $C$ and $w(E) = e^{-2\beta E}/\bar{\rho}(E)$, something rather nice happens as
\begin{equation}
\frac{\mathcal{W}^2}{\beta^2} = \int dE\, w(E) \Delta n(E)^2 = \sum_{m, m'} c_m c_{m'} \int dE \,w(E) \varphi_m(E) \varphi_{m'}(E) = \sum_m c_m^2,
\end{equation}
where $\mathcal{W}^2$ is still the random squared distance between ensemble members and we used orthonormality of the modes $\int \,dE \,w(E) \varphi_m(E)\varphi_{m'}(E) = \delta_{mm'}$ (which follows from orthonormality of the eigenmodes $\chi_m$). So the BW distance is simply the squared length of the $\mathbf{c}$ vector in flat space. The
statistics of the coefficients follow directly: they are projections,
$c_m=\int\dd E\,w(E)\,\varphi_m(E)\,\Delta n(E)$, so their covariance is inherited from the count
correlator. Using $w\,\varphi_m=\sqrt{w}\,\chi_m$, the correlator
$\langle\Delta n(E)\Delta n(E')\rangle=2\langle n(E)n(E')\rangle_{\rm c}$ of \eqref{eq:Gammadef},
and the eigenvalue equation of $C$,
\begin{align}\label{eq:csquared}
\langle c_m c_{m'}\rangle&=\int \dd E\,\dd E'\,\sqrt{w(E)}\,\chi_m(E)\,
\big\langle\Delta n(E)\,\Delta n(E')\big\rangle\,\sqrt{w(E')}\,\chi_{m'}(E')
\nonumber
\\
&=2\int \dd E\,\dd E'\,\chi_m(E)\, C(E,E')\,\chi_{m'}(E')=2\lambda_m\,\delta_{mm'}.
\end{align}
The coefficients of different modes are uncorrelated (this is what makes the principal axes
principal), and they are Gaussian by the central limit theorems of Section~\ref{ss:rig}, hence
independent. Taking the mean over the ensemble reproduces
$\langle\mathcal W^2\rangle=\beta^2\sum_m\langle c_m^2\rangle=2\beta^2\Tr C$, matching
\eqref{eq:rigform}.
To recap the geometric meaning, (\ref{eq:csquared}) is saying that the typical squared spread of theory pairs in the $m$'th direction is $2\lambda_m$, set by the eigenvalue $\lambda_m$ of $C$, and the corresponding density/number fluctuation is $\varphi_m(E)$. This becomes even more obvious when introducing the unit variance zero mean independent Gaussian random variables $z_m = c_m/\sqrt{2\lambda_m}$: we obtain the form
\begin{equation}\label{eq:genchi2}
\mathcal{W}^2 = 2\beta^2 \sum_m \lambda_m z_m^2.
\end{equation}
This tells us that the BW distance follows a generalized $\chi^2$ distribution\footnote{The $\chi^2$ distribution is simply the distribution of a sum of squares of independent unit Gaussians. It is positively skewed and has longer tails than a Gaussian distribution.}. We will come back to plot the distribution, once we calculate the eigenvalues explicitly.

While $\varphi_m$ modes relate most intuitively to the spectral density fluctuations, the $\chi_m$ modes are more natural for the BW distance because they carry the suppression of high energy fluctuations, precisely suppressing the region to which the BW distance is blind. The resulting picture of the modes is shown in Fig.~\ref{fig:modesconcept}.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{draft_figs/modes_concept.pdf}
\caption{What the eigenmodes of $C$ mean (schematic). (a)~Different theories have spectral densities
$\rho(E)$ that scatter around the mean $\bar\rho(E)$ at \emph{all} energies: the bare fluctuation does
not decay at large $E$. The BW distance, however, weights the spectrum by the Boltzmann factor
$w(E)=\ee^{-2\beta E}/\bar\rho$ (shaded window), so it only registers the low-energy edge. (b)~Through
that weight, the principal modes the distance sees (the eigenmodes $\chi_m=\sqrt{w}\,\delta\rho$ of $C$,
ranked by eigenvalue) are edge-localized: the softest ``breathing'' mode (largest $\lambda$) is a
coherent low-energy reweighting, higher modes resolve finer structure with smaller amplitude. The
localization is the weight, not the fluctuations; the bare patterns $\varphi_m=\chi_m/\sqrt w$ extend to
high $E$. The numerically diagonalized JT modes of Fig.~\ref{fig:modes} are the precise version of this cartoon.
\emph{Amplitudes are exaggerated for visibility}: relative to the mean density (taken $O(1)$ here) the
true fluctuations are $O(\ee^{-S})$ (the microscopic rigidity is exponentially small), whereas the
figure draws them at $O(1)$.}
\label{fig:modesconcept}
\end{figure}

To construct that eigensystem we write $C$ explicitly. Inserting the Schwarzian density
$\bar\rho(E)=(\ee^{S_0}/2\pi^2)\sinh(2\pi\sqrt E)$ and the double-trumpet correlator \eqref{eq:numcov}
into the kernel \eqref{eq:Cop} gives the covariance operator of JT:
\begin{equation}\label{eq:CJT}
  C(E,E')=\frac{1}{2\pi^2}\sqrt{\,w(E)\,w(E')}\,\ln\frac{\sqrt E+\sqrt{E'}}{|\sqrt E-\sqrt{E'}|},\qquad
  w(E)=\frac{\ee^{-2\beta E}}{\bar\rho(E)}=\frac{2\pi^2\,\ee^{-S_0}\,\ee^{-2\beta E}}{\sinh(2\pi\sqrt E)} ,
\end{equation}
a symmetric kernel on $L^2(\dd E)$: the smooth Boltzmann envelope $w(E)$, peaked at small $\mathcal{O}(1)$ energies,
times the scale-free logarithmic kernel. 

The logarithmic kernel on its own is not compact but the Boltzmann envelope $w(E)$ discretizes it:
$w$ decays like a Gaussian in $k=\sqrt E$, so $C$ is Hilbert--Schmidt,
$\Tr C^2<\infty$, hence compact, with a discrete ladder of positive
eigenvalues $\lambda_1\ge\lambda_2\ge\cdots\to0$ and orthonormal eigenfunctions $\chi_m(E)$. The
discreteness is only marginal: $\sum_m\lambda_m^2=\Tr C^2$ converges while $\sum_m\lambda_m=\Tr C$
diverges logarithmically, finite only once the plateau caps the ladder at $m\sim\ee^{S_0}$. This is the same
cutoff-free-versus-cutoff-dependent split behind the mean and the variance.

We diagonalize $C$ in the natural variable $k=\sqrt E$, where the kernel depends on $k\pm k'$ and
$\dd E=2k\,\dd k$; folding the Jacobian into the weight, $C$ is unitarily equivalent to the symmetric
operator on $L^2(\dd k)$ with kernel
\begin{equation}\label{eq:Aksym}
  A(k,k')=u(k)\,u(k')\,\ln\frac{k+k'}{|k-k'|},\qquad
  u(k)=\sqrt{\frac{k}{\sinh 2\pi k}}\;\ee^{-\beta k^2}
\end{equation}
(up to the overall scale $e^{-S_0}$ that only multiplies each eigenvalue). Discretized on a uniform $k$-grid by the Nystr\"om rule (off-diagonal
entries $A(k_a,k_b)\,\Delta k$, the integrable diagonal log replaced by its exact cell average
$\ln(4k_a/\Delta k)+1$), this real symmetric matrix is diagonalized
directly, with no discreteness put in by hand; the ladder is a property of the smooth operator
\eqref{eq:CJT}.

These modes are shown in Fig.~\ref{fig:modes}. Mode $m$ carries $m-1$ nodes and is localized on the
thermally active edge $E\lesssim\beta^{-1}$; the oscillations bunch toward $E=0$ because the natural
variable is $\sqrt E$, in which they are evenly spaced. Ranked by eigenvalue, they are the independent
patterns of spectral deviation $\delta\rho(E)$ along which ensemble members differ.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{draft_figs/jt_mode_figure.pdf}
\caption{Principal modes of the theory cloud, from a fine-grid continuum diagonalization of the
genus-zero BW covariance \eqref{eq:numcov} at $\beta=1$ (no discreteness imposed). (a)~The lowest
energy eigenmodes $\chi_m(E)$: mode $m$ has $m-1$ nodes and sits on the thermal edge, the oscillations
bunching toward $E=0$ because the natural variable is $\sqrt E$. (b)~The eigenvalue ladder
$\lambda_m/\lambda_1$ (log--log) against the $1/m$ guide: the canonical
Hilbert--Schmidt-but-not-trace-class spectrum $\lambda_m\propto1/m$, falling slightly faster than
$1/m$ at the edge (so $\sum_m\lambda_m^2<\infty$ but $\sum_m\lambda_m$ diverges, requiring the plateau
cutoff $m\lesssim\ee^{S_0}$).}
\label{fig:modes}
\end{figure}

The largest eigenvalue in Fig.~\ref{fig:modes}, and thus the most typical fluctuation through which ensemble members differ, corresponds to the smoothest eigenmode: a ``breathing'' deformation, almost a parallel shift of the spectrum. Higher, more rapidly fluctuating modes are subleading. This is the same structure as one finds when diagonalizing a log correlation in position space by a Fourier transform into momentum space, in which the correlator is simply $1/k$; for GUE the exact statement is Johansson's diagonalization of the eigenvalue fluctuations in Chebyshev/Fourier modes with the $1/m$ ladder~\cite{Johansson}, the arc-variable form of which appears in App.~\ref{app:gue}.

The ladder
reproduces the moments of Section~\ref{sec:var} as a check: $\sum_m\lambda_m^2<\infty$ gives the finite
variance $\Tr C^2$, while $\sum_m\lambda_m$ diverges logarithmically and, cut by the plateau at
$m\sim\ee^{S_0}$ ($\sum_m^{\,\sim\ee^{S_0}}1/m\sim S_0$), returns the lone $S_0$ of $\Tr C$ found
directly there. Geometrically the cloud is therefore a thin, highly anisotropic shell: members differ
\emph{most} in the coarse, low-energy weight of their spectra and \emph{least} in fine,
level-by-level detail. One distinction is worth keeping sharp, since the two statements
``dominated by a single mode'' and ``$\Deff\sim S_0^2$'' would otherwise collide: the breathing
mode dominates the \emph{fluctuations} of the distance, carrying
$\lambda_1^2/\Tr C^2\simeq0.69$ of $\Var(\mathcal W^2)$ at $\beta=1$, while of the \emph{mean}
distance $\Tr C$, whose ladder must be summed to the plateau cutoff, it carries only
$\lambda_1/\Tr C\simeq1.3/S_0$. Both are true at once because the variance is cutoff-free and
top-heavy while the mean is spread democratically over the $\sim\ee^{S_0}$-mode tail; it is the
latter that makes the effective dimension large.

\begin{figure}[t]\centering
\includegraphics[width=0.56\textwidth]{draft_figs/jt_distribution.pdf}
\caption{The JT BW-distance distribution, centered and standardized (hence $S_0$-independent): the
generalized $\chi^2$ \eqref{eq:genchi2} built from the eigenvalues $\lambda_m$ of the numerically
diagonalized covariance operator $C$ (at $\beta=1$; the standardized shape moves by $<2\%$ across
$\beta\in[\tfrac14,4]$). It is strongly right-skewed (skewness $\simeq1.82$) and never approaches the
Gaussian (dashed).}\label{fig:jtdist}
\end{figure}

The full distribution of $\mathcal{W}^2$, the generalized $\chi^2$ form of (\ref{eq:genchi2}), is shown in Fig.~\ref{fig:jtdist} together with a Gaussian comparison. The distribution is clearly non-Gaussian with positive skewness (right tail longer than left tail) and longer tailed (excess kurtosis). All dependence on $S_0$ is in the mean and the variance, which disappear in the relative units used in the plot. The generalized
$\chi^2$ \eqref{eq:genchi2} is confirmed directly in GUE, where it reproduces the measured distribution in
both peak and tail (Fig.~\ref{fig:guedist}, App.~\ref{app:gue}).

\subsection{Concentration, effective dimensionality and anisotropy}\label{ss:shape}
In $\mathbf{c}$ space the distribution of pairs of theories (recalling that a single vector $\mathbf{c}$ relates to the difference between two randomly sampled theories) has the measure
\begin{equation}
d\mu = d^L c \,e^{-\sum_m \frac{c_m^2}{4\lambda_m}}.
\end{equation}
Since the dimensionality $L$ is high the measure increases rapidly with $|c|$ as $d^L c\propto |c|^{L-1} d|c|$, while the exponential factor decays with $|c|$. This has the effect that the space of typical $\mathbf{c}$ values gets squeezed to a thin shell where the hypersphere volume and the Gaussian suppression get balanced.
The shell structure explains the at first contradictory sounding statement that the mean distance between the theory pairs is much larger than the standard deviation of the distance: the typical separation of a pair is the shell's radius, while the fluctuation in separations is only the shell's thickness.
Along the directions where $\lambda_m$ is very small the theories barely move at all, so those directions are effectively frozen. We can introduce an effective dimensionality that measures how many directions are participating in the BW distance. If there were $K$ eigenvalues of roughly equal size $\bar{\lambda}$ and the others were much smaller, then
\begin{equation}
\Tr C \approx K \bar{\lambda},\quad \Tr C^2 \approx K\bar{\lambda}^2.
\end{equation}
Solving for $K$ leads to the effective dimension
\begin{equation}
\Deff = \frac{(\Tr C)^2}{\Tr C^2} = \frac{2\,\Wbar^2}{\Var(\mathcal W^2)}.
\end{equation}
While in our case the split between large and small eigenvalues is not clear cut, we will use this as a definition of the effective dimensionality of the theory cloud. From the established results (\ref{eq:JTvalue}) and (\ref{eq:JTvar}) we see that
\begin{equation}
\Deff = \frac{J(\beta)^2}{I(\beta)} S_0^2 ,
\end{equation}
at leading logarithm.\footnote{Keeping the constants: with the sine-kernel bracket (footnote
under \eqref{eq:Sig2BW}) and the level-versus-count shift of Section~\ref{ss:rig},
$\Tr C\propto S_0+c(\beta)$ with
$c(\beta)=\langle\ln(8\pi E\bar\rho)\rangle_w+\gamma+1-\tfrac{\pi^2}{6}-S_0\simeq-3.5$ at
$\beta=1$ ($w=\ee^{-2\beta E}/\bar\rho$), so the finite-$S_0$ form is
$\Deff\simeq0.42\,(S_0-3.5)^2$: at $S_0=20$ a $33\%$ suppression. These are the same constants
that put the finite-$N$ kernel prediction on the GUE data in App.~\ref{app:gue}.}
The coefficient $J(\beta)^2/I(\beta)$ is plotted in Fig.~\ref{fig:deffcoeff}: it is constant to a
few percent across three decades of temperature, equal to $0.42$ at $\beta=1$ and flowing onto the
universal pure-edge value $4/\pi^2$ as $\beta\to\infty$. 

The growth with $S_0^2$ is tested directly in random-matrix numerics in App.~\ref{app:gue}, with the number of
thermally active levels, $n_{\rm part}\equiv(\sum_n a_n)^2/\sum_n a_n^2$ for the Boltzmann weights
$a_n=\ee^{-\beta E_n}$, playing the role of $\ee^{S_0}$: across GUE ensembles of
size $N=200$--$600$ the measured effective dimension grows logarithmically at every temperature,
climbing from $3$ to $25$ with no sign of saturation. At these sizes the \emph{coefficient} of the
growth is, however, not yet the universal one: resolved in temperature, the measured slopes
$[\partial\sqrt{\Deff}/\partial\ln N]^2$ drift from $0.23$ at $\beta=4$ to $0.49$ at
$\beta=\tfrac18$, tracking a genuine $\beta$-dependence of the GUE target (the finite semicircle
band interpolates between the single-edge $4/\pi^2$ and a both-edges-active $6/\pi^2$,
App.~\ref{app:gue}) on top of a finite-size suppression that decays only logarithmically. The
numerics therefore test the logarithmic form and the predicted drift of its coefficient rather
than the asymptotic value itself --- and, with the two $O(1)$ covariance constants supplied (the
sine-kernel bracket and the level-versus-count shift of Section~\ref{ss:rig}), the same kernel
predicts the measured finite-$N$ values with \emph{no free parameters}, to a few percent across
the grid (App.~\ref{app:gue}). The single-edge rigidity behind the lone logarithm --- the silent
threshold of Section~\ref{ss:ff} --- is confirmed separately and directly: the measured variance
of the count in the threshold-anchored window carries the index-variance prefactor $1/2\pi^2$,
half the two-edge Dyson--Mehta value (App.~\ref{app:gue}).

\begin{figure}[t]\centering
\includegraphics[width=0.58\textwidth]{draft_figs/deff_coeff.pdf}
\caption{The coefficient of the effective dimension, $\Deff/S_0^2=J(\beta)^2/I(\beta)$, across
three decades of temperature: constant to a few percent, drifting monotonically onto the universal
pure-$\sqrt E$-edge value $4/\pi^2\simeq0.405$ (dashed) as the thermal weight concentrates on the
spectral edge. At $\beta=1$ the value is $0.419$. The $\beta\to0$ limit is finite as well,
$J(0)^2/I(0)\simeq0.431$ (dash-dotted) with $J(0)=1/8$ exactly: at high temperature the integrals
are cut off by the $\sinh$ growth of the density rather than by the Boltzmann factor, so nothing
diverges as $\beta\to0$.}\label{fig:deffcoeff}\end{figure}

For the purpose of distances the cloud
behaves like points on a sphere of \emph{concentration dimension} $\Deff\sim S_0^2$. The shell is, however, far from round. As the eigenvalues have the approximate $\lambda_m\sim 1/m$ form, the first eigenmode is the dominant direction in which the cloud is most elongated, while smaller eigenvalues (larger $m$) correspond to directions in which the cloud is less and less spread. So it could be characterized as a thin shell ellipsoid with approximately $\ee^{-S_0/2}/\sqrt{m}$ spread in the $m$'th direction.

\section{Low temperatures: the Airy edge and SYK}\label{sec:airy}
The mean of Section~\ref{ss:value}, and the geometry built on it, used the \emph{smooth} Schwarzian density,
valid while the Boltzmann weight $\ee^{-2\beta E}$ is spread over many levels. As the temperature
drops the weight is squeezed toward the bottom of the spectrum, and once $\beta$ reaches the
exponentially large scale $\ee^{2S_0/3}$ it resolves only the lowest few levels, where the spectrum is
discrete and the smooth density fails. The physics there is the universal \emph{soft edge} of a
chaotic spectrum~\cite{BGS}: the lowest eigenvalues form the \emph{Airy point process}~\cite{Forrester} and the ground state $E_1$
fluctuates with the \emph{Tracy--Widom} law. This is the regime SYK at accessible $N$
(Section~\ref{ss:sykmain}) occupies, so we set up the BW distance there.

\paragraph{Edge scaling.} Near threshold the Schwarzian density vanishes as $\bar\rho(E)\simeq c\sqrt E$,
$c=\ee^{S_0}/\pi$, so the mean count $\bar n(E)=\tfrac23 cE^{3/2}$ becomes of order unity (the first level)
at the edge scale $E\sim(\pi c)^{-2/3}=\ee^{-2S_0/3}$. This fixes the crossover: the ramp results
hold for $\beta\ll\ee^{2S_0/3}$, the edge regime is $\beta\gtrsim\ee^{2S_0/3}$, and the whole edge
physics is a universal function of the single dimensionless temperature
$\tau=\beta\,\ee^{-2S_0/3}$. In Airy units, $E_k=\ee^{-2S_0/3}\,b_k$: the levels near threshold
form the Airy point process $\{b_k\}$, with $b_1$ the (reflected) Tracy--Widom variable, and the
Boltzmann weights become $\ee^{-\beta E_k}=\ee^{-\tau b_k}$.

\paragraph{High temperature: matching the bulk.} For $\tau\ll1$ many edge levels are thermally
active, and the BW distance returns to the continuum form \eqref{eq:rigform} with the edge
density $\bar\rho=c\sqrt E$ and the number variance $\Sigma^2\simeq S(E)/2\pi^2$ of
\eqref{eq:Sig2BW}\footnote{the Airy-process counting variance carries the same single-edge logarithm,
$\tfrac{3}{4\pi^2}\ln T=\tfrac{1}{2\pi^2}\ln\bar n$ in the edge variable \cite{Soshnikov}}, with the difference that the energy dependence from the entropy cannot be dropped
\begin{equation}\label{eq:airyhiT}
  \Wbar\simeq\frac{\beta^2}{\pi^2}\int_0^\infty\!\dd E\;\ee^{-2\beta E}\,\frac{S(E)}{c\sqrt E}
  \simeq\frac{S\,\beta^2}{\pi^2c}\sqrt{\frac{\pi}{2\beta}}
  =\frac{1}{\sqrt{2\pi}}\,S\,\beta^{3/2}\,\ee^{-S_0},
\end{equation}
with $ S=\ln\bar n(1/\beta)=S_0-\tfrac32\ln\beta+O(1)$ the entropy at the thermally dominant energy, in agreement with the large-$\beta$ limit
of the bulk result \eqref{eq:JTvalue} ($J(\beta)\to1/(2\sqrt{2\pi\beta})$), with \emph{no free
constant}. In the dimensionless variable, $\bar n(1/\beta)=\tfrac{2}{3\pi}\tau^{-3/2}$ gives
$S=\tfrac32\ln(1/\tau)+O(1)$, so
\begin{equation}\label{eq:FhiT}
  \Wbar\equiv F(\tau)\simeq\frac{3}{2\sqrt{2\pi}}\,\tau^{3/2}\ln(1/\tau),\qquad\tau\ll1,
\end{equation}
where we defined the scaling function $F(\tau)$. The $\Wbar\sim S\,\ee^{-S}$ of Section~\ref{ss:value} is the $\beta\sim1$ value of a curve that in fact
\emph{grows} as $\beta^{3/2}$ on cooling, reaching $O(1)$ at the crossover. The variance matches in
parallel: from \eqref{eq:JTvar}, $\Var(\mathcal W^2)\propto\tau^3$ at large $\beta$ while
$\Wbar^2\propto\tau^3\ln^2(1/\tau)$, so $\Deff\propto\ln^2(1/\tau)$ falls smoothly through $O(1)$
at the same crossover (Fig.~\ref{fig:airyedge}b).

\paragraph{The very low temperature BW distance.} For very low temperatures the linearization in $\beta$ times the level fluctuations, leading to (\ref{eq:cont}), breaks down and we need to step back to the exact formula \eqref{eq:exactid}, which in Airy units gives,
\begin{equation}\label{eq:Wairy}
  \Wbar(\beta)=2\sum_k\Var\!\big(\ee^{-\beta E_k}\big)=2\sum_k\Var_{\rm Airy}\!\big(\ee^{-\tau b_k}\big),
\end{equation}
now summed over the Airy levels; in a non-perturbative completion of JT, the level-by-level
inputs to this sum are available from the Fredholm-determinant construction
of~\cite{JohnsonFred,JohnsonMicro}.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/bw_airy_edge_v3.pdf}
\caption{The BW distance in the Airy edge regime as a universal function of the dimensionless
temperature $\tau=\beta\,\ee^{-2S_0/3}$ (edge of the Dumitriu--Edelman tridiagonal ensemble at
Dyson index two~\cite{DumitriuEdelman}, whose soft-edge limit is the Airy point
process~\cite{RRV};
$1050$ realizations of the $100$ lowest edge levels $b_k$, with weights $\ee^{-\tau b_k}$).
(a)~The mean; at low temperature it approaches the lowest-level Tracy--Widom fluctuation
$2\Var(\ee^{-\tau b_1})$ (dashed). (b)~The effective dimension falls through unity toward zero.
(c)~The skewness grows. Diamonds: SYK $N{=}18$ ($2100$ realizations); triangles: $N{=}22$ ($590$
realizations), with $\tau=\beta\sigma$ and the edge scale $\sigma$ fitted to the ensemble-mean
edge levels; filled symbols raw spectra, open symbols width-unfolded. The systematic offset from
the master curve, and its origin in the collective coupling fluctuations, are analyzed in
Section~\ref{ss:sykmain} and App.~\ref{app:syk}.}\label{fig:airyedge}
\end{figure}

\paragraph{Single Tracy--Widom mode, and the FZZT brane.} For $\tau\gtrsim1$
only the lowest level survives the Boltzmann filter\footnote{Doubly so: the next level sits a
typical gap $\langle b_2-b_1\rangle\approx1.9$ Airy units higher, and its deep-tail events are
two-brane configurations of action $2I$, giving
$\langle\ee^{-2\tau b_2}\rangle\sim\ee^{\tau^3/6}\ll\ee^{2\tau^3/3}$.},
\begin{equation}\label{eq:lowTvar}
  F(\tau)\;\longrightarrow\;2\Var\big(\ee^{-\tau b_1}\big)
  =2\Big[\big\langle\ee^{-2\tau b_1}\big\rangle-\big\langle\ee^{-\tau b_1}\big\rangle^2\Big],
\end{equation}
and its statistics are set by a single eigenvalue-instanton~\cite{David91,Shenker90}, an FZZT
brane~\cite{FZZ,Teschner}. In the matrix model, the lowest eigenvalue dipping below zero is
one charge of the Coulomb gas pulled out of the droplet into the classically forbidden region
$E<0$, and its action is the work done against the mean force of the remaining gas. That force is
encoded in the same function as the density: the resolvent
$R(E)=\int\dd E'\,\bar\rho(E')/(E-E')$ jumps by $2\pi i\bar\rho$ across the support, and the
saddle point condition \emph{on} the support fixes its continuation
\emph{off} the support to $\mathcal F(E)=2\pi|\bar\rho(E)|$: the analytically continued density \emph{is}
the tunneling force. The action is therefore the area under the continued density,
\begin{equation}\label{eq:braneaction}
  I(E)=2\pi\!\int_E^0|\bar\rho(E')|\,\dd E'=\tfrac{4\pi c}{3}\,|E|^{3/2}=\tfrac43\,\ee^{S_0}|E|^{3/2},
\end{equation}
with $|\bar\rho|=c\sqrt{|E|}$ the near-threshold continuation. This is the JT FZZT-brane
action~\cite{SSS,Johnson,OkuyamaSakai}
$\propto\ee^{S_0}|E|^{3/2}$; in Airy units it reads $\tfrac43|s|^{3/2}$, the Tracy--Widom tail
exponent. The ground state then has the large-deviation tail $\propto\ee^{-I(E_1)}$, and the
moments of its weight are forbidden-region integrals evaluated by saddle point,
\begin{equation}\label{eq:branesaddle}
  \big\langle\ee^{-n\beta E_1}\big\rangle\;\sim\;\int_{-\infty}^{0}\!\dd E\;\ee^{\,n\beta|E|-I(E)},
  \qquad n\beta=2\,\ee^{S_0}\sqrt{|E_1^*|}\;\;\Rightarrow\;\;
  |E_1^*|=\tfrac14(n\beta)^2\ee^{-2S_0},
\end{equation}
\begin{equation}\label{eq:branemoments}
  \big\langle\ee^{-n\beta E_1}\big\rangle\;\sim\;
  \exp\Big[\tfrac1{12}(n\beta)^3\ee^{-2S_0}\Big]=\ee^{(n\tau)^3/12}:
\end{equation}
the cubic exponent is the Legendre transform of the $\tfrac43|s|^{3/2}$ brane action (the
Tracy--Widom right-tail exponent~\cite{MajumdarSchehr}), whence the known cubic growth of the
Tracy--Widom moment generating function, the brane
action accumulating as cooling pushes the saddle $|E_1^*|$ deeper. The Gaussian fluctuation about
the saddle restores the prefactor: the moments are large-argument Airy partition functions,
$Z_1(n\tau)\equiv\langle\ee^{-n\tau b_1}\rangle\simeq\ee^{(n\tau)^3/12}\big/\big[2\sqrt\pi\,(n\tau)^{3/2}\big]$
\cite{OkuyamaSakai}. Hence
$F(\tau)\simeq2Z_1(2\tau)=\ee^{2\tau^3/3}\big/\big[2\sqrt{2\pi}\,\tau^{3/2}\big]$ at large $\tau$,
dominated by the second moment. The effective dimension follows from the same moments, with no new
input: the tail-dominated limit of $\Deff=2\Wbar^2/\Var(\mathcal W^2)$ is
\begin{equation}\label{eq:DeffRenyi}
  \Deff\;\simeq\;\frac{4\,Z_1(2\tau)^2}{Z_1(4\tau)}\;=\;4\,\ee^{S_2}\;\simeq\;\frac{2}{\sqrt\pi\,\tau^{3/2}}\,\ee^{-4\tau^3},
  \qquad S_2=2\ln Z_1(2\tau)-\ln Z_1(4\tau):
\end{equation}
$S_2$ is precisely the second R\'enyi entropy of the thermal ensemble of brane positions at
inverse temperature $2\tau$: the effective dimension counts how many brane configurations the
thermal weight effectively occupies, in the same way that $(\Tr C)^2/\Tr C^2$ counts the
effectively excited covariance modes in the bulk: a counting that is literal while $S_2>0$, and
which past $\Deff\sim1$ turns into a measure of how completely the rare deep-tail configurations
dominate. It \emph{collapses} ($\Deff\to0$) as they take over, and the distribution of $\mathcal W^2$ develops a tail
heavier than the bulk generalized-$\chi^2$ of Section~\ref{ss:modes}. 

The collapse of $\Deff\to 0$ can be seen as a massive failure of self averaging: typical values
not only fluctuate by a large amount compared to the mean, but even the mean diverges from typical
draws, because the BW distance is dominated by rare tail events: branes tunneling into the
negative-energy region.
The analogue of the breathing mode of Section~\ref{sec:geom} is here
literally $E_1$.

\begin{figure}[t]\centering
\includegraphics[width=0.78\textwidth]{draft_figs/syk_cloud_3d.pdf}
\caption{The unfolded SYK theory cloud ($2100$ realizations, $N{=}18$, $\beta{=}2$) in its three
leading covariance eigendirections, coloured by ground-state energy $E_0$ and drawn at true
relative scale: the box proportions equal the data ranges (variance shares in parentheses), and
the $c_3$ axis carries the same range as $c_2$ to make the flattening visible. The cloud is a
thin, strongly anisotropic shell dominated by the breathing direction, with the ground-state
energy grading along it; the grey floor points are the projection onto the $(c_1,c_2)$ plane.
Coordinates are in units of the breathing standard deviation $\sigma_1$.}
\label{fig:sykcloud}\end{figure}

\subsection{SYK: the gravitational ensemble member by member}\label{ss:sykmain}
We test the picture against the Sachdev--Ye--Kitaev model, whose disorder ensemble is a
microscopic realization of the near-extremal gravitational ensemble, and, crucially, one whose
members can be held in the hand: each disorder realization is an actual theory, a point of the
cloud, so the geometry of Section~\ref{sec:geom} can be reconstructed directly. We exactly diagonalize
Majorana $q{=}4$ SYK~\cite{SachdevYe,Kitaev,MaldacenaStanford} in a single fermion-parity sector,
chosen so that the sector statistics lie in the GUE class, at $N{=}18$ ($2100$ realizations) and
$N{=}22$ ($590$ realizations), at $\beta=2$; the model conventions, the symmetry bookkeeping and
the statistics checks are collected in App.~\ref{app:syk}. The thermal window then holds
$n_{\rm part}\approx27$ levels at $N{=}18$ ($77$ at $N{=}22$), the soft-edge regime of this
section. The asymptotic ramp-regime scalings ($\Deff\sim S^2$ foremost) live at large
$n_{\rm part}$ (the ramp itself is visible in SYK exact
diagonalization~\cite{CGHPSSST}, but the slow $\ln\bar n$ and $S^2$ growths require windows of
$10^2$--$10^3$ levels at high statistics, out of reach there) and are tested with GUE in
App.~\ref{app:gue}.

The SYK disorder ensemble is not, as such, the ensemble dual to a single gravitational theory:
its dominant fluctuations move each member's smooth spectral data (the overall energy scale
first among them), whereas the double-scaled matrix ensemble of JT holds the spectral curve
fixed, with only the microstates fluctuating around it. Studying the raw ensemble therefore
means studying a family of theories with slightly different coarse data (to leading order the
same theory in different units, $H\to\lambda H$), while the question posed in this paper is
the opposite one: the shape of the ensemble at \emph{fixed} coarse data. Reducing the former to
the latter is the standard unfolding procedure of spectral
statistics~\cite{Mehta,CGHPSSST,GHST}: it quotients out the coarse directions member by member,
leaving the microstate fluctuations that the wormhole computes. The details of the unfolding process we implement are in App.~\ref{app:syk}.

\paragraph{On the master curves, and the large-$N$ trend.} On the Airy master curves of
Fig.~\ref{fig:airyedge} the SYK points probe the high-temperature side of the edge crossover
($\tau\lesssim1$), the Tracy--Widom-dominated tail being charted by the Airy ensemble itself.
The SYK means sit systematically above the master curve, and the excess grows along it: the raw
means by a factor $3$--$4$ at $\tau\approx0.1$, rising to $30$--$60$ by $\tau\approx0.75$, reduced
by width-unfolding to roughly $2$--$9$. The unfolded \emph{skewness}, by contrast, lies on the
master curve at every $\tau$, the best agreement in Fig.~\ref{fig:airyedge}, while the raw
skewness scatters far off it. The offset in the means arises from the same collective
fluctuations unfolding attempts to remove, a removal that gets more and more difficult at large
$N$.\footnote{
Width-unfolding removes roughly half of the offset at both sizes
(the coupling-norm share), and the remainder is the residual wander of the spectral edge, which
\emph{grows} in Airy units with $N$. The fluctuations that move us from one gravitational theory
to another are relatively small, of order $1/N^2$; but the edge sits at extensive energy, so they
move the density of states at the absolute scale $\Delta E\sim1/N$. The Airy edge, by contrast,
lives in an exponentially narrow window, $\Delta E_{\rm Airy}\sim\ee^{-2S_0/3}$ with
$S_0\propto N$. Zooming to the edge at larger $N$, these fluctuations therefore overwhelm the
universal edge physics, and unfolding cannot remove them all (App.~\ref{app:syk}).} 

\paragraph{The ensemble cloud.} With the unfolding at hand, Figure~\ref{fig:sykcloud} shows the
resulting theory cloud: the strongly anisotropic ellipsoid of Section~\ref{sec:geom}, dominated by
a single ``breathing'' axis that tracks the ground-state energy. One possible source of confusion
is worth clearing up. In Section~\ref{ss:modes} we described the cloud as a thin shell, yet the
displayed point cloud looks filled in rather than hollow. There is no tension: the shell lives in
the \emph{radial} coordinate of the full high-dimensional cloud, the squared distance to the
ensemble-mean theory (equal in expectation to half the BW distance between two draws). Any
low-dimensional projection of a high-dimensional shell looks filled, just as the marginals of a
high-dimensional Gaussian do. The shell is thin when many modes contribute,
$\mathrm{std}/\mathrm{mean}\sim1/\sqrt{\Deff}$: sharply so in the bulk regime, where
asymptotically $\Deff\simeq0.42\,S_0^2$, while in the edge regime shown here $\Deff=O(1)$ (App.~\ref{app:syk}) and
the shell is only incipient. What is fully developed at accessible sizes is the anisotropy.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/syk_profiles.pdf}
\caption{The SYK ensemble microscopically ($N{=}18$, $\beta{=}2$). (a)~Gaussian-smoothed spectral
densities (width $0.05$, about one edge gap) of three draws spanning the breathing distribution
(the $6\%$, $50\%$ and $94\%$ quantiles of $c_1$), against the ensemble mean (black); the dotted
line indicates the Boltzmann window $\ee^{-2\beta E}$ through which the BW distance reads the
spectrum. (b)~The counting fluctuation $\delta n(E)=n(E)-\bar n(E)$ of the same three draws after
width unfolding: it stays of order one (the shaded band is the ensemble standard deviation),
while uncorrelated levels would fill the growing Poisson envelope $\pm\sqrt{\bar n}$ (dashed).
This bounded wander is the spectral rigidity the double trumpet computes. (c)~The same
fluctuations decomposed onto the principal modes of the cloud covariance: bars are each draw's
coefficients $c_m/\sigma_1$; the dashed envelope is the $\pm1/\sqrt m$ scaling found to be a
reasonable approximation of the mode sizes at order-one temperatures (Section~\ref{ss:modes}). The
fluctuation is dominated by the leading ``breathing'' mode.}
\label{fig:sykprofiles}\end{figure}

\paragraph{The ensemble microscopically.} Figure~\ref{fig:sykprofiles} shows the same content at
the level of the spectra themselves: the smoothed densities of individual draws breathe
coherently around the ensemble mean (a); after unfolding, their counting fluctuations stay of
order one inside the growing Poisson envelope (b), the spectral rigidity the double trumpet
computes, and decompose onto the principal modes of the cloud covariance with the breathing
mode dominant (c). The mode structure itself survives the split intact (the actual mode functions and the eigenvalues are shown in Fig.~\ref{fig:sykmodes},
App.~\ref{app:syk}): raw or unfolded, the
eigenvectors of the cloud covariance carry $m{-}1$ nodes and are localized on the thermal edge,
the structure predicted by the continuum diagonalization of Section~\ref{ss:modes}, while the
eigenvalue ladder falls distinctly faster than the asymptotic $1/m$ in this edge regime: a factor
${\sim}3$ below it already at $m=2$ for the unfolded cloud (${\sim}6$ raw) in
Fig.~\ref{fig:sykmodes}(b), with the GUE control, at ${\sim}1.5$, sitting closest to $1/m$. The per-draw mode amplitudes in panel~(c) of Figure~\ref{fig:sykprofiles} show
the same steepening against the dashed $1/\sqrt{m}$ envelope.
The robust microscopic statement of this section is geometric: the
gravitational ensemble is visible as an anisotropic, breathing-dominated point cloud whose
universal core carries the wormhole's mode structure.

\section{Discussion}\label{sec:disc}
\paragraph{A tight, self-averaging ensemble.} The BW self-distance is a direct \emph{metric}
measure of the width of the cloud of theories the gravitational path integral averages over, and
the cloud it reveals is unusually simple: exponentially small, of typical separation
$\sqrt{\Wbar}\sim\sqrt{S}\,\ee^{-S/2}$ (Section~\ref{sec:geom}), and self-averaging (because its effective dimension
grows, asymptotically as $\Deff\simeq0.42\,S^2$), a single typical pair of draws realizing the
ensemble-mean separation to relative accuracy $\sim1/S$ (Section~\ref{ss:shape}). This sharpens, at the
metric level, the sense in which gravity computes an ensemble rather than a theory: the ensemble is
genuine (the separation is nonzero, set by the wormhole and regulated by the plateau), but it
is narrow and self-averaging, so for distance-based observables a single typical member nearly
stands in for the whole. The averaging behind the factorization puzzle is, in this metric, a
parametrically small effect. This bears on a live interpretational question: Johnson has argued,
from the same non-perturbative matrix-model data, that a definite discrete microstate spectrum
underlies JT gravity, extracted level by level via Fredholm
determinants~\cite{JohnsonFred,JohnsonMicro}, with the ensemble a calculational device and the
factorization puzzle thereby dissolved. The cloud computed here is the complementary, ensemble
reading of the same level distributions: the per-level distributions, which
in~\cite{JohnsonMicro} blur a single physical spectrum, are, read as an ensemble, precisely the
cloud's extent. The BW distance quantifies how much hangs on the choice between the readings: a
normalized self-distance $\sim S\,\ee^{-2S}$, so at order-one temperatures the ensemble, if it is
one, is operationally almost a point (at the Airy-edge temperatures of Section~\ref{sec:airy},
where a single level dominates, the readings genuinely part ways). The BW distance is a functional of the spectra
alone (the minimization over $U$ discards the relative eigenbasis), so the cloud characterized
here is the ensemble's \emph{spectral} projection. In the matrix model, where a member is its
spectrum, the distinction is empty; for a microscopic ensemble like SYK it is not.

\paragraph{Distinct theories, and a resolution floor.} Everything above concerns two draws from
\emph{one} ensemble, where the smooth spectra coincide and the entire distance is the variance term
of $\langle\Delta n^2\rangle=\langle\Delta n\rangle^2+\Var(\Delta n)$. The companion
paper~\cite{KeranenBW} occupies the opposite end: two macroscopically distinct theories (BTZ at
different cosmological constant, a $T\bar T$ deformation), where the mean term dominates and
becomes the horizon-area comparator $\tfrac18(\delta A/4G)^2$. When both terms are present, the
rigidity computed here is the \emph{noise floor} under the comparator: in the normalised distance
of~\cite{KeranenBW},
$\langle\tilde{\mathcal W}^2\rangle\simeq\tfrac18(\delta A/4G)^2+O(S\,\ee^{-2S})$, so a difference
in horizon area is resolvable only down to $\delta A/4G\sim\sqrt S\,\ee^{-S}$. Below that scale two
geometries are, for the BW metric, the same point of the cloud, an irreducible graininess of
theory space at the scale of the level spacing itself, as it should be: with $\ee^{S}$ states to
tell apart, no spectral metric can resolve theories more finely than their levels are spaced.
(Within JT itself the area reading of the smooth term is unavailable, as the controlled
deformations act on the density essentially linearly, adding states rather than moving a
horizon~\cite{WittenDef,MaxfieldTuriaci}; the mixed regime therefore properly lives in
higher-dimensional near-extremal settings.)

\paragraph{What the wormhole computes.} The double trumpet does not bridge two members of the
ensemble; it is the \emph{covariance} of the ensemble: the shape of the
cloud, not a tube between theories. (This statistics reading of wormholes has been developed for
boundary data beyond the spectrum~\cite{PRSW,BelindeBoer,CCHM}; within a single draw the wormhole
saddle persists, factorization being restored by coupling-sensitive ``half-wormhole''
contributions~\cite{SSSY}.) Indeed, to the order computed here the BW distance is a
functional of the connected spectral form factor: \eqref{eq:master} reads
$\langle Z(\beta{+}it)Z(\beta{-}it)\rangle_{\rm c}$ over the ramp, from the window scale to the
Heisenberg time (the rigidity--form-factor link being itself classical~\cite{Berry85,Mehta}),
and the cumulant tower is built from the same two-boundary data (Section~\ref{ss:cumulants}): no
gravitational amplitude enters that the moments of $Z$ would not already supply. Read
deflationarily, the calculation is a repackaging. But the question ran the other way: the BW
distance is \emph{given} (an optimal-transport metric defined with no reference to gravity),
and the result is that this metric has a sharp gravitational identity: it \emph{is} the spectral
rigidity, the ramp regulated by the plateau, explicit in JT. What survives either reading is
structural. The metric organizes the two-boundary data into a geometry (size, principal modes,
concentration) and into a self-averaging pairwise diagnostic of chaos: $\Wbar\sim S\,\ee^{-S}$
for a rigid spectrum against an unsuppressed $O(1)$ for uncorrelated levels (Section~\ref{ss:value}),
sharp already from a single pair of draws, where the form factor at fixed time is not
self-averaging at all~\cite{Prange}.

\paragraph{Scope: the near-extremal band.} The relation \eqref{eq:master} is itself
dimension-independent; what is not automatic is the clean output. The weight
$\ee^{-2\beta E}/\bar\rho$ drives the distance to the bottom of the spectrum, so everything turns
on whether the bottom is a macroscopic chaotic band or the lowest few levels. A near-extremal
throat~\cite{nearextremal} makes it the former: the $\ee^{S_0}$-enhanced density puts
$\sim\ee^{S_0}$ microstates inside the thermal window, the rigidity logarithm builds to
$\Sigma^2\sim S_0/2\pi^2$, and the JT results follow verbatim, for charged or rotating black
holes and any setting with a Schwarzian throat. Absent the enhancement, the distance localizes on
the first handful of levels: black-hole microstate statistics \emph{without} a near-extremal limit
fall outside the clean $S\,\ee^{-S}$ form. The fine-grained statistics of these lowest states in
pure 3d gravity is a developing subject that has seen a great deal of interesting recent
progress~\cite{BOSW,MaxfieldTuriaci,CollierEberhardtMuhlmannZhang,DiUbaldoPerlmutter,JafferisEtAl}.

\paragraph{Open directions.} The main structural gap is precisely that \emph{non-extremal} case.
Away from a near-extremal throat the Boltzmann weight still drives the distance to the bottom of
the spectrum, but the bottom now holds only the lowest few chaotic levels: the BW distance becomes
a near-edge observable: the machinery of Section~\ref{sec:airy}, the master function and its brane
tail, anchored to the edge of a generic black-hole band rather than an $\ee^{S_0}$-enhanced one.
Developing this regime would extend the analysis to black holes without a near-extremal limit, in
any dimension. BTZ would be the natural first target.

\medskip
\noindent In one line: the gravitational path integral equips the space of theories it averages
over with a metric; in JT that metric is the spectral form factor read as geometry: an
exponentially small, stiff cloud, its fluctuations led by a single breathing mode, sharp enough that a single pair of draws
already measures it.

\paragraph*{Note on the preparation of this work.} This paper was written in a back-and-forth
collaboration between Claude (Anthropic; models Opus 4.8 and Fable 5) and VK, over a time frame
of a few weeks around June 2026, outside VK's main professional activity (quantitative finance,
currently machine learning). Claude did all the calculations first, and VK checked them by hand
or by independent simulation --- except for the SYK appendix, which is Claude's throughout.
Writing was likewise done first by Claude; VK reviewed it and rewrote some sections. The GUE
appendix (App.~\ref{app:gue}) was reworked in November 2026, after VK judged the original pooled
fit too optimistic: the $\beta$-resolved reanalysis and the regenerated ensembles there are
Claude's (Fable 5), cross-checked against the anchors of the original run. As internal quality
control before any human review, the manuscript was examined by several referee agents prompted
as experts in their subfields (JT gravity, random matrix theory, and quantum information/black
holes), whose reports led to revisions. A near-final version was then reviewed, in several
passes, by Claude Fable 5.2 in a separate session that had taken no part in the writing. It read
the manuscript and figures, recomputed the quoted JT constants, and ran its own GUE simulations.
Its reports led to the sharpened scope statements in the abstract and Sections~\ref{sec:geom}
and~\ref{sec:airy}, the corrected bookkeeping in \eqref{eq:ZZmicro}, and a number of smaller
fixes. Two quantitative statements originate in that review: the level-versus-count constant of
Section~\ref{ss:rig}, which was found numerically and is not derived, and the finite-$N$
prediction it enables in App.~\ref{app:gue}; both were then reproduced independently by the
authors. This was not independent peer review: the reviewer is a model of the same family as the
co-author, and it re-examined revisions made in response to its own comments. It did not rerun
the SYK numerics, and of the references it checked only the Johnson entries. Responsibility for
all content rests with VK.
\newpage
\appendix
\section{Anatomy of the SYK ensemble}\label{app:syk}
This appendix records the model bookkeeping behind Section~\ref{ss:sykmain} and the quantitative
decomposition of the SYK theory cloud into its collective and universal parts.

\paragraph{Model and data sets.} We diagonalize
$H=\sum_{i<j<k<l}J_{ijkl}\,\gamma_i\gamma_j\gamma_k\gamma_l$ with
$\langle J_{ijkl}^2\rangle=3!/N^3$ and $\gamma_i^2=1$, in a single fermion-parity sector:
dimension $256$ at $N{=}18$ and $1024$ at $N{=}22$. For $N\equiv2,6\ (\mathrm{mod}\ 8)$ each
parity sector lies in the GUE class~\cite{YouLudwigXu,GarciaGarciaVerbaarschot,CGHPSSST}, matching
the double-scaled/JT ramp~\cite{doublecone}, and the two parity sectors are exactly degenerate, so
fixing one is mandatory for level statistics; the measured mean gap-ratio
statistic~\cite{OganesyanHuse} is $\langle r\rangle=0.60$, the GUE value~\cite{ABGR}. Width
unfolding rescales each member's spectrum by the one overall factor that matches its second
moment to the ensemble mean, $E\to E\sqrt{\langle m_2\rangle/m_2}$; no shift arises, since
$\Tr H=0$ identically in a parity sector. This is the one-parameter version of the standard
unfolding by the smooth counting function used for GUE in App.~\ref{app:gue}; asymptotically in
$N$ every low sample moment fluctuates at relative order $1/N^2$, so ever more collective modes
cross the exponentially shrinking universal scales and a full per-sample unfolding by each
member's smooth density becomes necessary, the standard practice in the SFF
literature~\cite{CGHPSSST,GHST}.

\paragraph{The collective fluctuations, measured.} The sample second moment
$\Tr H^2/\mathcal D=\sum_a J_a^2$ fluctuates between draws by $\sqrt{2/M}=2.6\%$ with
$M=\binom{N}{4}=3060$ at $N{=}18$, and the measured value agrees ($2.56\%$; since
$\Tr H^2/\mathcal D=\sum_a J_a^2$ is an identity, this is a consistency check of the pipeline
rather than independent physics); the cubic and quartic sample moments fluctuate at similar
order~\cite{JiaVerbaarschot}. These collective fluctuations are power-law small in $1/N$, parametrically \emph{larger}
than the $\sqrt{S_0}\,\ee^{-S_0}$ amplitude at which the smooth density breathes in the matrix
model (Section~\ref{ss:rig}), and at $N{=}18$ they dominate the raw cloud: the three lowest sample
moments explain $72\%$ of $\Var(E_0)$, against $22\%$ in a GUE control at matched $n_{\rm part}$,
which has no collective modes; and the matched GUE cloud has breathing share (the leading
eigenvalue's fraction $\lambda_1/\sum_m\lambda_m$ of the cloud covariance) $52\%$, not the raw SYK
$84\%$ (with a comparable $E_0$-alignment $|\mathrm{corr}(c_1,E_0)|=0.90$, where the alignment is
generic to the edge regime; the anomalous \emph{magnitude} is not).

\paragraph{The split.} The two contributions separate cleanly. Unfolding each member by its own
spectral width drops the breathing share from $84\%$ to $71\%$; removing all three low moments
(regressing the weighted-level vectors on the sample $(m_2,m_3,m_4)$ and subtracting the fitted
part) lands the cloud on the GUE baseline (share $0.48$ against $0.46$ for the GUE control
processed through the same moment removal, with the residual $E_0$ fluctuation $0.42$ mean gaps
vs.\ GUE's $0.47$; the slight undershoot of the Tracy--Widom value reflects the regression
absorbing a little genuine edge fluctuation, which is exactly why the baseline is processed
identically). The raw SYK cloud is therefore a \emph{mixture}: roughly two thirds collective
smooth-density fluctuation (each pair of draws differs slightly in its coarse density, the
microscopic finite-$N$ analogue of comparing two theories with different smooth spectra, the
regime of the companion paper~\cite{KeranenBW}), riding on a universal rigidity cloud that
quantitatively matches GUE. Unfolding performs, member by member, precisely the
smooth-versus-rigidity split that the master relation \eqref{eq:master} formalizes: the wormhole
cloud is the unfolded one. In the JT matrix model there is nothing to remove: the coarse density
carries no independent fluctuation at all (its ``breathing'' is the long-wavelength part of the
double trumpet itself, of relative size $\sqrt{S_0}\,\ee^{-S_0}$, already included), whereas the
SYK coupling scale wanders at $\sim\sqrt{2/M}\sim1/N^2$, which with $S_0\propto N$ dwarfs every
$\ee^{-S_0}$ effect in this paper at any $N$, not merely at accessible ones. Unfolding is thus
not a discarding of data but a scheme choice: measuring each member's temperature in its own
coupling: fixing $\beta$ in units of the sample's bandwidth rather than absolutely.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/syk_modes_N18_unfolded.pdf}
\caption{Cloud principal modes from SYK ($N{=}18$, $\beta{=}2$, $2100$ realizations, unfolded
spectra). (a)~Eigenfunctions in energy: mode $m$ has $m{-}1$ nodes, edge-localized, matching the
double-trumpet prediction of Fig.~\ref{fig:modes}; the structure is unchanged between raw and
unfolded clouds. (b)~Eigenvalue ladders: steeper than the $1/m$ ramp asymptote in the edge regime;
the collective mode inflates $\lambda_1$ of the raw ladder, and the GUE control (no collective
modes) sits closest to $1/m$. The panels' mode index $i$ is the text's $m$.}\label{fig:sykmodes}\end{figure}

\paragraph{Edge-regime numbers and the size trend.} At accessible $N$ the effective dimension is
$O(1)$ ($\Deff=1.4$ raw, $1.9$ unfolded, against $3.1$ for the matched GUE control), the variance
is carried by essentially the single breathing mode, and $P(\mathcal W^2)$ is strongly
right-skewed. The $N{=}22$ set confirms the size trend of Section~\ref{ss:sykmain} directly: the
coupling-norm fluctuation is $1.6\%$ against the predicted $\sqrt{2/\binom{22}{4}}=1.65\%$, the
three low moments now explain $76\%$ of $\Var(E_0)$ (against $72\%$ at $N{=}18$), and the raw
breathing share rises from $84\%$ to $90\%$, a trend that could be mistaken for deepening edge
domination, and is in fact the collective mode outgrowing the exponentially shrinking universal
scale: in Airy units the residual edge wander grows as $\sim\ee^{2S_0/3}/N^2$ up to factors
polynomial in $N$ (for SYK $S_0=s_0N$ with $s_0\approx0.232$ at
$q{=}4$~\cite{MaldacenaStanford}), so the exponential wins. On the master curves of
Fig.~\ref{fig:airyedge} (SYK points placed by fitting the edge scale $\sigma$, $\tau=\beta\sigma$,
to the ensemble-mean edge levels) the growth is seen directly: the width-unfolded
$\mathrm{std}(b_1)$ is $1.15$ at $N{=}18$ and $1.56$ at $N{=}22$ (raw: $1.48$ and
$2.04$), against the Tracy--Widom $0.90$. The $\sigma$-fit protocol itself introduces no such
offset: a GUE control ($N{=}200$, $7500$ realizations) placed on the master curve by the identical
fit lands on it to $1$--$2\%$ across $\tau=0.04$--$0.34$, with $\mathrm{std}(b_1)=0.89$: the
SYK offset is collective, not a density-shape artifact of the protocol.

\section{GUE tests of the bulk-regime predictions}\label{app:gue}
The SYK runs of Section~\ref{ss:sykmain} realize the gravitational ensemble \emph{member by member}, but at
accessible $N$ the Boltzmann weight sits on the soft spectral edge (the Airy/Tracy--Widom regime),
where $\Deff=O(1)$ and the variance is carried by a single breathing mode, itself dominated by
the collective coupling fluctuations identified there. The bulk, ramp-regime
predictions of Sections~\ref{sec:setup}--\ref{sec:geom} (the logarithmic rigidity, the growth
$\Deff\sim S^2$, the generalized-$\chi^2$ law, and the mode tower) only become visible once
the thermal window holds many levels, $n_{\rm part}\sim10^2$--$10^3$, which is out of reach for SYK
exact diagonalization. The Gaussian unitary ensemble is the natural testbed: it is the universal
bulk limit whose two-level correlator is exactly the sine-kernel ramp (the bulk double trumpet),
its \emph{lower} soft edge plays the role of the JT threshold (same Airy class, same $\sqrt E$
density exponent, same logarithmic count covariance \eqref{eq:numcov} near it), and
$n_{\rm part}$ is tuned freely through the matrix size $N$ and the temperature. We diagonalize
GUE in the semicircle normalization (eigenvalues on $[-\sqrt2,\sqrt2]$), with $7500/3600/2400$
realizations at $N=200/400/600$ on a grid $\beta\in[0.125,4]$, and form the BW distance by the
exact comonotone (rank) pairing of
\eqref{eq:bwtwoforms} on the absolute weights $a_n=\ee^{-\beta E_n}$ (without
subtracting each draw's ground state), pairing distinct realizations. One methodological note:
pair-based estimates of the moments of $\mathcal W^2$ reuse each realization in many pairs, so
naive errors are invalid; every error bar below is a bootstrap over \emph{realizations},
re-pairing within each resample.

\paragraph{Rigidity and the linearization.} With the spectra unfolded by the exact semicircle
counting function, the number variance in a bulk window of $L$ mean levels grows logarithmically
with the predicted slope: measured $0.103$ against $1/\pi^2=0.101$, the \emph{two}-endpoint
(Dyson--Mehta) slope, twice the single-edge $1/2\pi^2$ of \eqref{eq:Sig2BW}, as appropriate for a
window with both edges in the bulk; the additive constant matches the two-edge
$(\ln2\pi L+\gamma+1)/\pi^2$ at the percent level. With the window instead \emph{anchored at the spectral threshold}, the configuration the BW
distance uses, the variance follows the \emph{single}-edge (index) form: in the arc variable
$E=-\sqrt2\cos\varphi$ the measured $\Var\,n(E)=\frac{1}{2\pi^2}\big[\ln N+3\ln\sin\varphi+c_0\big]$
across the band ($c_0\simeq3.7$; deviations only inside the Airy zones), and its growth from
$N=200$ to $600$ is $0.047\pm0.012$ against the single-edge $\frac{1}{2\pi^2}\ln3=0.056$, the
two-edge $0.111$ excluded: the direct form of the silent threshold of Section~\ref{ss:ff}.
(Polynomial unfolding inflates
the slope by $\sim\!20\%$; a residual quoted in an earlier version of these numerics was that
artifact.) Independently, the exact distance $\Wbar=2\sum_n\Var(a_n)$ agrees with the linearized
rigidity form $2\beta^2\sum_n\mu_n^2\,\Var(E_n)$ of \eqref{eq:linsteps} to $0.1\%$ for
$\beta\le2$ and $1\%$ at $\beta=6$, confirming the small-fluctuation linearization of
Section~\ref{ss:rig}. Neither warrants a figure.

\paragraph{Counting statistics and the Wick baseline.} The discreteness constants of
Section~\ref{ss:dtsq} are measured on the same unfolded spectra ($N=600$). The fourth cumulant of the
count in a window of $L$ mean spacings, pooled over disjoint windows in the central third of the
spectrum, carries a unit-period oscillation in $L$ (the subleading Fisher--Hartwig branches
\cite{AbanovIvanovQian}) about the asymptotic constant; phase-averaged over $L\in[4,5)$ it
gives $\kappa_4=-0.017(2)$ against the predicted $-24\zeta(3)/(2\pi)^4=-0.0185$ of
\eqref{eq:FHk4}. The Wick baseline for the moments of $\mathcal W^2$ is built from the measured
level-weight covariance $\hat S_{nm}=\Cov(a_n,a_m)$: comparing the measured mean, variance and
skewness against $2\Tr\hat S$, $8\Tr\hat S^2$ and $64\Tr\hat S^3/(8\Tr\hat S^2)^{3/2}$ gives the
excesses quoted in Section~\ref{ss:dtsq} ($1\%$ on the variance deep in the bulk, growing to
$\sim\!10\%$ as the weight moves onto the edge), and the joint fourth cumulant of the counts in
adjacent windows, standardized by their variances, is bounded, $|\kappa_{22}|\lesssim0.01$.

\paragraph{Self-averaging: $\Deff$ grows, with a drifting coefficient (Fig.~\ref{fig:gueself}).}
The headline of the GUE suite: the effective dimension grows logarithmically at \emph{every}
temperature, from $3.2$ at $n_{\rm part}=30$ to $25$ at $n_{\rm part}\simeq600$, with no sign of
the saturation an equicorrelated cloud would force. An earlier version of these numerics
summarized the growth by a single pooled fit $\sqrt{\Deff}=a\ln n_{\rm part}+b$ over the whole
$(N,\beta)$ grid, finding $a^2=0.42\pm0.07$, numerically the universal edge coefficient of
Fig.~\ref{fig:deffcoeff}; that agreement was too optimistic, and we retract it in favor of the
$\beta$-resolved analysis below. The pooled form assumes $\Deff$ is a function of $n_{\rm part}$
alone, but $\ln n_{\rm part}=\ln N+\ln g(\beta)$ conflates the two variables, and for GUE the
true coefficient depends on $\beta$: in the arc variable $E=-\sqrt2\cos\varphi$ the smoothed
count covariance of the semicircle is
\begin{equation}\label{eq:arccov}
  \big\langle n(E)\,n(E')\big\rangle_{\rm c}
  =\frac{1}{2\pi^2}\,\ln\frac{\sin\frac{\varphi+\varphi'}{2}}{\big|\sin\frac{\varphi-\varphi'}{2}\big|}
  =\frac{1}{2\pi^2}\sum_{m\ge1}\frac{2}{m}\,\sin m\varphi\,\sin m\varphi'
\end{equation}
(the Fourier diagonalization of GUE fluctuations that underlies Johansson's
CLT~\cite{Johansson}; verified on the data with no free parameters, rms deviation below the
statistical error; its lower-edge limit is \eqref{eq:numcov}), and the trace ratio built on it exactly as in
Section~\ref{ss:shape} gives a $\beta$-dependent target
$a_{\rm sc}^2(\beta)=J_{\rm sc}^2/I_{\rm sc}$, with
$J_{\rm sc}=\int_0^\pi\dd\varphi\,\ee^{-2\beta E(\varphi)}$ and
$I_{\rm sc}=\iint_0^\pi\dd\varphi\,\dd\varphi'\,\ee^{-2\beta(E+E')}\ln^2[\,\cdot\,]$ the squared-log
double integral. It interpolates between the single-edge $4/\pi^2\simeq0.41$ as $\beta\to\infty$
and, because the Fourier modes in \eqref{eq:arccov} carry the $1/m$ ladder of
Section~\ref{ss:modes}, the exact value $6/\pi^2\simeq0.61$ at $\beta\to0$, where both band edges
are active: across the measured grid the target itself moves by $50\%$.

Resolved in temperature, the measured slopes
$a_{\rm meas}^2(\beta)=[\partial\sqrt{\Deff}/\partial\ln N]^2$ (three sizes per $\beta$) drift
from $0.23\pm0.03$ at $\beta=4$ to $0.49\pm0.11$ at $\beta=\tfrac18$ --- the predicted direction
and a comparable magnitude of drift --- while sitting systematically below the asymptotic curve
(Fig.~\ref{fig:gueself}b). The gap is not Gaussianity: Wick traces of the \emph{measured} weight
covariance reproduce the pair-measured $\Deff$ to $1$--$4\%$ across the whole grid. It is two
$O(1)$ constants in the covariance, and both can be identified. First, the diagonal of
\eqref{eq:arccov} regulated at the universal local cutoff carries the bracket constant
$\gamma+1+3\ln2\simeq3.66$, measured here as $3.7\pm0.2$: the $8\pi$ form of the footnote under
\eqref{eq:Sig2BW}. Second, the distance is built from the \emph{level-position} variance, which
sits below the count variance by the integer-count constant of Section~\ref{ss:rig}:
$\bar\rho^2\,\Var(E_n)=\Sigma^2-\tfrac1{12}$, measured (bootstrap over realizations, pooled over
$N=200$--$600$ with the residual inter-size scatter folded into the error) as $0.085\pm0.004$
against $\tfrac1{12}=0.083$. With both constants in place, the kernel
\eqref{eq:arccov} evaluated at the ensemble-mean level positions predicts, with \emph{no free
parameters}, every measured $\Deff$ on the grid to $1$--$3\%$, degrading to $6\%$ only at the
most edge-dominated point ($N{=}200$, $\beta{=}4$), where Airy statistics take over; the open
squares of Fig.~\ref{fig:gueself}b are the slopes of this prediction. The asymptotic coefficient
itself is still approached only logarithmically, the constants being $O(1)$ against
$\ln N\simeq5.3$--$6.4$, but the approach is now modeled rather than merely bounded. The pooled
fit, regressing this drifting, constant-shifted slope on the conflated variable, averaged it into
a number that happened to land on the universal value (its $\chi^2/\mathrm{dof}\approx13$ was the
warning). What the data establish is therefore: logarithmic growth of $\Deff$ at every $\beta$
(the self-averaging), the predicted drift of its coefficient, quantitative agreement with the
finite-$N$ covariance model, and the single-edge rigidity confirmed directly above; the two-edge
coefficient ($a^2\simeq0.8$ in the pooled language) is excluded by every measured slope. The mechanism behind the growth is the
decay of the displacement correlation, measured at $N{=}600$ in the lower-mid spectrum:
$\mathrm{corr}(E_n,E_m)=0.77,\,0.70,\,0.62,\,0.52,\,0.44,\,0.37,\,0.28$ at separations
$|n-m|=1,2,4,\ldots,64$: the cutoff-free off-diagonal of \eqref{eq:numcov}.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/gue_deff_v4.pdf}
\caption{The effective dimension in GUE (comonotone BW distance on absolute weights;
bootstrap-over-realizations errors). (a)~$\Deff$ against $n_{\rm part}$: growth at every
temperature; grey lines join equal-$\beta$ points across $N=200,400,600$ and fan away from the
retired pooled fit (dashed), which mixes the two variables. (b)~The coefficient, resolved in
temperature: measured slopes $[\partial\sqrt{\Deff}/\partial\ln N]^2$ against the asymptotic
semicircle target $J_{\rm sc}^2/I_{\rm sc}$ of \eqref{eq:arccov}, which interpolates between the
single-edge $4/\pi^2$ and the both-edges $6/\pi^2$. The slopes drift as predicted; the open
squares are the slopes of the finite-$N$ kernel prediction with both $O(1)$ constants included
(no free parameters), which tracks the data within errors. The pooled $0.42\pm0.07$ band is shown
for reference.}\label{fig:gueself}\end{figure}

\paragraph{The distribution: a split-sample test (Fig.~\ref{fig:guedist}).} Diagonalizing the
sample covariance of the weighted levels on \emph{one half} of the realizations gives eigenvalues
$\nu_m$, and \eqref{eq:genchi2} predicts $\mathcal W^2=\sum_m2\nu_m z_m^2$; the histogram is
measured on the held-out half ($N=400$, $\beta=0.25$), so the comparison has no free parameters
and no reuse of data. The law is reproduced in peak and tail; the moments give
$\mathrm{std}/\mathrm{mean}=0.304$ measured versus $0.316$ predicted and skewness $1.39$ versus
$1.62$. The residuals have three identified sources: finite-sample noise in the covariance inflates
the predicted $\Tr S^p$ (a relative bias $\sim\Deff/R$ with $R$ the realizations behind the
covariance), the leading-Wick corrections of Section~\ref{ss:dtsq} enter at the few-percent level, and
the sample skewness of a right-skewed law is itself biased downward at $O(10^3)$ effective
samples.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{draft_figs/gue_genchi2_v2.pdf}
\caption{Split-sample test of the generalized $\chi^2$ law ($N=400$, $\beta=0.25$, normalized by
the mean): the prediction \eqref{eq:genchi2} is built from the covariance eigenvalues of one half
of the realizations, the histogram from the held-out half: no free parameters, no data reuse.
(a)~Linear; (b)~log scale.}\label{fig:guedist}\end{figure}

\paragraph{Principal modes.} The eigenmodes of the sample covariance reproduce the tower of
Section~\ref{ss:modes} exactly as in SYK: the leading modes carry $m-1$ nodes, edge-localized, with the
leading ``breathing'' mode holding $25\%$ of the variance at $\beta=1$ followed by the slow tail
($12\%,7\%,5\%,4\%,\dots$) of the anisotropic shell, and the eigenvalue ladder falls close to
(though slightly steeper than) the $1/m$ ramp asymptote, as expected at these modest,
edge-regime $n_{\rm part}$; the GUE ladder is included directly in Fig.~\ref{fig:sykmodes}(b), so
no separate figure is needed here.

Together with Section~\ref{ss:sykmain}, GUE and SYK bracket the picture: SYK realizes the gravitational
ensemble member by member (its universal core, once the collective coupling fluctuations are
unfolded away, matching the GUE edge), while GUE, reaching the large
$n_{\rm part}$ where the universal ramp controls everything, tests the bulk-regime predictions
the edge cannot expose: the logarithmic growth of $\Deff$ (the content of $\Deff\sim S^2$) is
confirmed at every temperature, with a coefficient that drifts as the finite band predicts and
approaches its asymptote only logarithmically.

\end{document}